\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{corollaryB}{Corollary B}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\rook}{\operatorname{rook}}
\newcommand{\Imm}{\operatorname{Imm}}
\newcommand{\lo}{\operatorname{lo}}
\newcommand{\hi}{\operatorname{hi}}
\newcommand{\std}{\operatorname{std}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\pos}{\operatorname{pos}}
\newcommand{\Cz}{\mathsf{C}_0}
\newcommand{\Rz}{\mathsf{R}_0}
\newcommand{\Cn}{\mathsf{C}_n}
\newcommand{\Rn}{\mathsf{R}_n}
\newcommand{\ins}{\operatorname{ins}}

\newcommand{\into}{\leftarrow}

\title[A Lewis Carroll identity for smooth KL immanants]{A Lewis Carroll identity for smooth Kazhdan--Lusztig immanants, and entry-pair log-modularity on totally nonnegative matrices}
\author{Shawn Krisman}
\date{November 29, 2026}

\begin{document}

\begin{abstract}
Let $v\in S_n$ avoid the patterns $1324$ and $2143$, so that the Kazhdan--Lusztig immanant $\Imm_v$ is, up to sign, the determinant of a matrix restricted to the band of the Bruhat interval $[v,w_0]$ (Chepuri--Sherman-Bennett).
For every pair of positions $i\ne k$ we prove a Lewis Carroll (Desnanot--Jacobi) identity in which all six terms are Kazhdan--Lusztig immanants of submatrices:
\begin{multline*}
\Imm_v(X)\,\Imm_{v^{(ik)}}\bigl(X(ik\mid v(i)v(k))\bigr)-\Imm_{v^{(i)}}\bigl(X(i\mid v(i))\bigr)\,\Imm_{v^{(k)}}\bigl(X(k\mid v(k))\bigr)\\
=-s\,\Imm_{y_1}\bigl(X(i\mid v(k))\bigr)\,\Imm_{y_2}\bigl(X(k\mid v(i))\bigr),
\end{multline*}
with $1324$- and $2143$-avoiding $y_1,y_2$ (explicit for non-inversions and for inversions with one swap cell in the band) and a sign $s=s(v;i,k)\in\{\pm1\}$ given by explicit rules, or with right side $0$.
The sign is $+1$ for every non-inversion, $-1$ for every inversion with exactly one ``swap cell'' in the band, and in the remaining case it is determined by a peel reduction that ends at one of four terminal pair types.
The combinatorial core is that every single row-and-column deletion of the band of $[v,w_0]$, inside or outside the band, has a rook set that is empty or an upper Bruhat interval with a smooth minimum.
As a consequence, $\Imm_v$ is log-submodular or log-supermodular in every pair of entries $(x_{i,v(i)},x_{k,v(k)})$ on totally nonnegative matrices, strictly on totally positive ones; for $v=e$ this is Koteljanskii's inequality.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Kazhdan--Lusztig immanants}
For $v\in S_n$ the \emph{Kazhdan--Lusztig immanant} of an $n\times n$ matrix $X=(x_{ij})$ is
\begin{equation}\label{eq:defimm}
\Imm_v(X)=\sum_{w\ge v}(-1)^{\ell(w)-\ell(v)}P_{w_0w,w_0v}(1)\,x_{0,w(0)}x_{1,w(1)}\cdots x_{n-1,w(n-1)},
\end{equation}
where $P_{x,y}$ are the Kazhdan--Lusztig polynomials, $\le$ is the Bruhat order and $w_0$ the longest element \cite{RS06,CSB21}.
(Throughout we index rows, columns, positions and values by $\{0,1,\dots,n-1\}$; the sign formulas of the main results involve only parities of sums of an even number of indices and are unchanged by a shift to $1$-indexing, while the insertion counts in the proofs are $0$-indexed.)
Thus $\Imm_e=\det$ and $\Imm_{w_0}(X)=x_{0,n-1}x_{1,n-2}\cdots x_{n-1,0}$.
Rhoades and Skandera showed that Kazhdan--Lusztig immanants are nonnegative on totally nonnegative (TNN) matrices \cite{RS06}, and Skandera showed that the dual canonical basis elements of $\mathbb C[SL_n]$ are Kazhdan--Lusztig immanants of matrices with repeated rows and columns \cite{Ska08}.

Call $v$ \emph{smooth} if it avoids the patterns $1324$ and $2143$; equivalently, the Schubert variety indexed by $w_0v$ is smooth \cite{LS90}.
For smooth $v$ all the relevant Kazhdan--Lusztig polynomials equal $1$, and Chepuri and Sherman-Bennett proved
\begin{equation}\label{eq:csb}
\Imm_v(X)=(-1)^{\ell(v)}\det\bigl(X|_{\Gamma_v}\bigr),
\end{equation}
where $\Gamma_v$ is the \emph{band} of $[v,w_0]$ (the smallest skew shape containing the graphs of all $w\ge v$, see \S\ref{sec:prelim}) and $X|_{\Gamma_v}$ is $X$ with the entries outside $\Gamma_v$ replaced by $0$ \cite[Cor.~3.6]{CSB21}, building on Sj\"ostrand's description of Bruhat intervals as rook placements \cite{Sjo07} (for the pattern class of Gasharov--Reiner \cite{GR02}).
Using Lewis Carroll's identity on~\eqref{eq:csb}, they showed that a smooth $\Imm_v$ is positive on $k$-positive matrices whenever $\Gamma_v$ contains no square of size $k+1$ \cite[Thm.~4.2, Thm.~4.18]{CSB21}, and extended this to dual canonical basis elements \cite{CSB23}.

\subsection{The question}
Since $\Imm_v(X)$ is multi-affine in the entries of $X$, for two entries $a=x_{i,v(i)}$ and $b=x_{k,v(k)}$ one can write $\Imm_v=\alpha+\beta a+\gamma b+\delta ab$ with $\alpha,\beta,\gamma,\delta$ independent of $a,b$, and
\[
\Delta_{ik}(X):=F\,\frac{\partial^2F}{\partial a\,\partial b}-\frac{\partial F}{\partial a}\frac{\partial F}{\partial b}=\alpha\delta-\beta\gamma,\qquad F=\Imm_v(X).
\]
The sign of $\Delta_{ik}$ on TNN matrices decides whether $\Imm_v$ is log-submodular ($\Delta\le0$) or log-supermodular ($\Delta\ge0$) in the pair $(a,b)$.
For $v=e$ and the diagonal entries this is the Koteljanskii inequality $\det X\cdot\det X(ik\mid ik)\le\det X(i\mid i)\det X(k\mid k)$ \cite{Kot50,FJ11}.
Here $X(I\mid J)$ denotes $X$ with the rows in $I$ and the columns in $J$ deleted.
We answer the question for every smooth $v$ and every pair of positions, by an identity.

\subsection{Main results}
For $\sigma\in S_n$ and a position $r$ let $\sigma^{(r)}\in S_{n-1}$ be the permutation obtained by deleting the entry in position $r$ and standardising the remaining values; similarly $\sigma^{(ik)}\in S_{n-2}$.
For a cell $(r,j)$ let $R_v(r\mid j)\subseteq S_{n-1}$ be the set of $\sigma^{(r)}$ over all $\sigma\in S_n$ with $\sigma(r)=j$ and $(x,\sigma(x))\in\Gamma_v$ for all $x\ne r$ (the rook set of the band with row $r$ and column $j$ deleted).
For positions $i<k$ the two \emph{swap cells} are $(i,v(k))$ and $(k,v(i))$.

The band $\Gamma_v$ consists of the cells $(x,j)$ with $\lo(x)\le j\le\hi(x)$, where
\[
\lo(x)=\min\{v(0),\dots,v(x)\},\qquad \hi(x)=\max\{v(x),\dots,v(n-1)\}.
\]
The four \emph{peels} of a smooth $v$ are the conditions
$\Cz$: $v$ is increasing after the position of $0$;
$\Rz$: the values $v(0),\dots,n-1$ occur at increasing positions;
$\Cn$: $v$ is increasing up to the position of $n-1$;
$\Rn$: the values $0,\dots,v(n-1)$ occur at increasing positions.
For an inversion $i<k$ (so $v(i)>v(k)$), a peel is \emph{good} for the pair unless, respectively, $v(k)=0$, $i=0$, $v(i)=n-1$ or $k=n-1$; applying it deletes the position of $0$, the position $0$, the position of $n-1$, or the position $n-1$ from $v$, and the pair $(i,k)$ follows its positions (\S\ref{ssec:transfer}).

\begin{theoremA}[Lewis Carroll identity for smooth KL immanants]
Let $v\in S_n$ avoid $1324$ and $2143$, and let $i<k$ be positions.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{(Principality and coupling.)} $R_v(i\mid v(k))$ and $R_v(k\mid v(i))$ are both empty, or they are Bruhat intervals $[y_1,w_0]$ and $[y_2,w_0]$ in $S_{n-1}$ with $y_1,y_2$ avoiding $1324$ and $2143$.
\item \emph{(Identity.)} For every $n\times n$ matrix $X$, with $a=x_{i,v(i)}$, $b=x_{k,v(k)}$, $F=\Imm_v(X)$ and subscripts denoting partial derivatives,
\begin{align*}
F\,F_{ab}-F_aF_b&=\Imm_v(X)\,\Imm_{v^{(ik)}}\bigl(X(ik\mid v(i)v(k))\bigr)\\
&\qquad-\Imm_{v^{(i)}}\bigl(X(i\mid v(i))\bigr)\,\Imm_{v^{(k)}}\bigl(X(k\mid v(k))\bigr)\\
&=-s(v;i,k)\,\Imm_{y_1}\bigl(X(i\mid v(k))\bigr)\,\Imm_{y_2}\bigl(X(k\mid v(i))\bigr),
\end{align*}
where $s(v;i,k)=(-1)^{i+k+v(i)+v(k)+\ell(y_1)+\ell(y_2)}$, and the right side is $0$ when the swap cells are empty.
\item \emph{(Sign.)}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $v(i)<v(k)$, the cells are nonempty and $s=+1$. With $\{x\in(i,k):v(i)<v(x)<v(k)\}=\{x_1<\dots<x_m\}$, $y_1=\sigma_C^{(i)}$ and $y_2=\sigma_D^{(k)}$, where $\sigma_C,\sigma_D$ are $v$ composed with the two rotations of the increasing chain $i,x_1,\dots,x_m,k$ \textup{(}$\sigma_C(i)=v(k)$, $\sigma_D(k)=v(i)$\textup{)}, and $\ell(y_1)\equiv\ell(v)+m+1+i+v(k)\pmod 2$.
\item If $v(i)>v(k)$, at most one swap cell lies in $\Gamma_v$. If exactly one does, the cells are nonempty and $s=-1$; the minimum at the in-band swap cell is $v$ composed with an explicit cycle of length $\lambda+\kappa+3$, and the other is $v$ composed with a cycle of length $\lambda+\kappa+2$, both flattened \textup{(}$\lambda,\kappa$ as in Theorem~\ref{thm:onein}, after rotation if $(k,v(i))$ is the in-band cell\textup{)}.
\item If $v(i)>v(k)$ and neither swap cell lies in $\Gamma_v$, reduce $(v;i,k)$ by peels that are available and good, in any order, until none applies. The terminal pair is of type $T_1$ \textup{(}$i=0$, $v(k)=0$\textup{)}, $T_4$ \textup{(}$k=n-1$, $v(i)=n-1$\textup{)}, $T_3$ \textup{(}$i=0$, $k=n-1$\textup{)} or $T_2$ \textup{(}$v(k)=0$, $v(i)=n-1$\textup{)}. \textup{(}At $T_1$ the pair is $(0,v^{-1}(0))$, at $T_3$ it is $(0,n-1)$.\textup{)} If the cells are nonempty, $s=-1$ at $T_1,T_4$ and $s=+1$ at $T_2,T_3$; a terminal pair of two types has empty cells. Every good peel preserves $s$, so the terminal sign does not depend on the order.
\end{enumerate}
\end{enumerate}
\end{theoremA}

\begin{corollaryB}[Entry-pair inequalities]
Let $v$, $i<k$, $a$, $b$ be as in Theorem~A and $\Delta_{ik}=F F_{ab}-F_aF_b$.
For every TNN matrix $X$, $\Delta_{ik}(X)$ is $0$ or has the sign $-s(v;i,k)$; on totally positive (TP) matrices it is nonzero whenever the swap cells are nonempty, and $\Delta_{ik}\equiv0$ when they are empty.
Since $\Delta_{ik}$ does not depend on $a,b$, this means: if the entries of $X$ other than $a,b$ agree with those of a TNN matrix, then for all real $a\le a'$, $b\le b'$
\[
F(a',b')F(a,b)-F(a',b)F(a,b')=(a'-a)(b'-b)\,\Delta_{ik}(X)
\]
is $\le0$ when $s=+1$ \textup{(}log-submodularity: all non-inversions, and the both-out inversions of terminal type $T_2,T_3$\textup{)} and $\ge0$ when $s=-1$ \textup{(}log-supermodularity: the inversions with one swap cell in $\Gamma_v$, and the both-out inversions of type $T_1,T_4$\textup{)}.
\end{corollaryB}

For $v=e$ every pair is a non-inversion, $y_1=y_2=e$, and Theorem~A is the Desnanot--Jacobi identity with the Koteljanskii inequality as Corollary~B.
For $v=w_0$ the swap cells are always empty and $\Imm_{w_0}$ is a monomial.
Two corner pairs are worth naming: $(0,v^{-1}(n-1))$ is a non-inversion (type (a)), and $(0,v^{-1}(0))$ is of type (b) or of type $T_1$; we call them the $\mathrm{SL}'$ and $\mathrm{SL}$ pairs.

Item (2) of Theorem~A is a formal consequence of~\eqref{eq:csb}, of item (1) and of the Desnanot--Jacobi identity (Proposition~\ref{prop:dj}): once the four cofactors of $X|_{\Gamma_v}$ that appear are known to be signed Kazhdan--Lusztig immanants, nothing else is needed.
The content of the paper is therefore combinatorial: the principality of all single deletions of the band (Theorem~\ref{thm:principal}) and the sign rules (Theorems~\ref{thm:noninv}, \ref{thm:onein}, \ref{thm:SL}, \ref{thm:corner}, \ref{thm:bothout}).
Corollary~B uses in addition the positivity of $\Imm_y$ on TP matrices for smooth $y$ \cite[Cor.~4.19]{CSB21}.

\subsection{Relation to earlier work}
\begin{itemize}[leftmargin=1.5em]
\item The identity $\rook(\Gamma_v)=[v,w_0]$ for smooth $v$ is due to Sj\"ostrand \cite{Sjo07} and Chepuri--Sherman-Bennett \cite[Prop.~3.5, Cor.~3.6]{CSB21}; we re-prove it along the way.
For the $n$ cells $(i,v(i))$ the deleted rook set is $[v^{(i)},w_0]$ by \cite[Prop.~4.17]{CSB21}, \cite[Prop.~3.8]{CSB23}.
At a cell $(r,j)$ at the end of a row or column of $\Gamma_v$, the slice $\{\sigma\ge v:\sigma(r)=j\}$ is principal for every $v$ by Tsukerman--Williams \cite[Thm.~4.1]{TW15}; for smooth $v$ this slice is the deleted rook set.
For all cells inside the band, principality admits a short geometric argument from the smoothness of torus-fixed loci (sketched in Remark~\ref{rem:geometry}, after Billey--Braden \cite[Thm.~10]{BB03}); we do not use it.
For cells outside the band we know no earlier statement.
\item Our peel lemma is Gasharov's factorisation \cite{Gas98} rephrased as an identity of bands; the corresponding fibre bundle structure of smooth Schubert varieties goes back to Ryan \cite{Rya87} and is developed by Richmond--Slofstra \cite{RS16}.
Our Lemma~\ref{lem:gasharov} is a form of Gasharov's lemma with a self-contained proof.
\item Chepuri and Sherman-Bennett's proof of \cite[Thm.~4.18]{CSB21} applies Lewis Carroll's identity on rows $a$, $v^{-1}(1)$ and columns $1$, $v(a)$ ($1$-indexed) when the last two bounding boxes of $[v,w_0]$ have the shape described there, and identifies the five relevant minors (the double deletion and four single deletions) with explicit smooth intervals; \cite[Prop.~3.9]{CSB23} records the resulting sign. In our notation this is Theorem~A for the one pair $(a,v^{-1}(1))$, a pair with exactly one swap cell in the band (type (b), $s=-1$), for every $v$ in that configuration. When $\Gamma_v$ has a single bounding box, \cite[Prop.~4.4, Cor.~4.5--4.7]{CSB21} and \cite[Prop.~3.3, Cor.~3.4]{CSB23} give the sign of every minor. The all-pairs statement, the non-inversion case, the coupling, and the both-out characterisation are, as far as we know, new.
\item For $v=e$, Theorem~A is the Desnanot--Jacobi identity and Corollary~B the Koteljanskii inequality \cite{Kot50,FJ11}.
Other quadratic inequalities for immanants (Lam--Postnikov--Pylyavskyy's Schur log-concavity \cite{LPP07}, Barrett--Johnson and hook-immanant inequalities \cite{SS22,Ska25}, and Kazhdan--Lusztig positivity of products of immanants of complementary submatrices \cite{RS06,McN26}) concern products of minors, character immanants, or linear inequalities; the only other quadratic inequalities for Kazhdan--Lusztig immanants we know of are two inequalities at singular indices in $S_4$ \cite[Prop.~9.3]{McN26}; we found none that states a sub- or supermodularity of Kazhdan--Lusztig immanants with a non-identity index.
\end{itemize}

\subsection{Motivation}
The question arose in an attempt to control sign patterns of interpolation determinants built from totally positive matrices in a transcendence problem, the integer case of the four exponentials conjecture ($2^t,3^t\in\mathbb Z\Rightarrow t\in\mathbb Z$), where the inequality for the two corner pairs was needed.
We do not use or discuss that context further; the paper is self-contained.

\subsection{Organisation}
\S\ref{sec:prelim} sets up bands, rook sets, the blocking criterion for minimal elements and the band-determinant form of smooth Kazhdan--Lusztig immanants.
\S\ref{sec:principal} proves principality of every single deletion (Theorem~\ref{thm:principal}) by a peel induction, and the transfer of swap signs along peels.
\S\ref{sec:cert} proves the explicit minima and signs for non-inversions and for one-in-band inversions by a minimum-certificate argument.
\S\ref{sec:bothout} treats the both-out inversions: a row-shift rule (Theorem~\ref{thm:jump}), the $\mathrm{SL}$ pair (Theorem~\ref{thm:SL}), the corner pair (Theorem~\ref{thm:corner}), and the reduction to terminal types (Theorem~\ref{thm:bothout}).
\S\ref{sec:proof} assembles Theorem~A and Corollary~B.
\S\ref{sec:beyond} discusses non-smooth $v$ and open problems.
\S\ref{sec:provenance} states the provenance of the results and how AI tools were used; the appendix records the exhaustive computer checks.

\section{Preliminaries}\label{sec:prelim}

\subsection{Permutations}
We write $\sigma\in S_n$ in one-line notation, $\sigma=\sigma(0)\sigma(1)\cdots\sigma(n-1)$, and think of $\sigma$ as the set of cells $(x,\sigma(x))$ of an $n\times n$ board (row $x$, column $\sigma(x)$).
$\ell(\sigma)$ is the number of inversions, $\sgn\sigma=(-1)^{\ell(\sigma)}$.
A permutation $\sigma$ \emph{contains} a pattern $\pi\in S_m$ if some positions $t_1<\dots<t_m$ have $\std(\sigma(t_1),\dots,\sigma(t_m))=\pi$, where $\std$ replaces a sequence of distinct integers by the permutation with the same relative order.
We write patterns $1$-indexed as usual ($1324$, $2143$) and say that we find a $1324$ ``at positions $t_1,t_2,t_3,t_4$'' when those entries form one.
For $\sigma\in S_n$ and a position $r$, $\sigma^{(r)}:=\std(\sigma(0),\dots,\widehat{\sigma(r)},\dots,\sigma(n-1))\in S_{n-1}$; $\sigma^{(ik)}$ deletes two positions.
Patterns of a smooth permutation are smooth, so $v^{(r)}$ and $v^{(ik)}$ are smooth when $v$ is.

\emph{Bruhat order.} For $\sigma\in S_n$ let $r_\sigma(x,y)=\#\{t\le x:\sigma(t)\le y\}$.
We use the Bruhat order with minimum $e$ and maximum $w_0=(n-1)\cdots 10$; then $\sigma\le\tau$ iff $r_\sigma(x,y)\ge r_\tau(x,y)$ for all $x,y$, iff for every $x$ the increasingly sorted list of $\tau(0),\dots,\tau(x)$ dominates that of $\sigma(0),\dots,\sigma(x)$ entrywise \cite[Thm.~2.1.5, Thm.~2.6.3]{BB05}.
The covers below $\sigma$ are $\sigma\cdot(a\ c)$ with $a<c$, $\sigma(a)>\sigma(c)$ and no $b\in(a,c)$ with $\sigma(c)<\sigma(b)<\sigma(a)$; here $\sigma\cdot(a\ c)$ exchanges the entries in positions $a$ and $c$.

\emph{Symmetries.} Transposition $\sigma\mapsto\sigma^{-1}$ (cells $(x,j)\mapsto(j,x)$) and rotation $\sigma\mapsto w_0\sigma w_0$ (cells $(x,j)\mapsto(n-1-x,n-1-j)$) preserve $\ell$, the Bruhat order, and the set of smooth permutations ($1324$ and $2143$ are fixed by both symmetries).

\subsection{Bands and rook sets}
\begin{definition}
A \emph{band} on an $n\times n$ board is a pair of weakly decreasing functions $\lo,\hi:\{0,\dots,n-1\}\to\mathbb Z$ with $0\le\lo$ and $\hi\le n-1$; row $x$ consists of the cells $(x,j)$ with $\lo(x)\le j\le\hi(x)$ (possibly none).
Its \emph{rook set} is $\rook(B)=\{\sigma\in S_n:\lo(x)\le\sigma(x)\le\hi(x)\text{ for all }x\}$.
For a cell $(r,j)$, $B(r\mid j)$ is the band on an $(n-1)\times(n-1)$ board obtained by deleting row $r$ and column $j$ and re-indexing; its functions are $\lo(x)-[\lo(x)>j]$ and $\hi(x)-[\hi(x)\ge j]$ on the remaining rows, again weakly decreasing.
\end{definition}

Thus $\rook(B(r\mid j))=\{\sigma^{(r)}:\sigma\in S_n,\ \sigma(r)=j,\ \lo(x)\le\sigma(x)\le\hi(x)\ (x\ne r)\}$.
Transposing a band gives a band (column $j$ meets the interval of rows $x$ with $\lo(x)\le j\le\hi(x)$, whose ends decrease with $j$), and so does rotating it by $180^\circ$; rook sets transform by $\sigma\mapsto\sigma^{-1}$ and $\sigma\mapsto w_0\sigma w_0$.

For $v\in S_n$ the band $\Gamma_v$ has $\lo(x)=\min\{v(0),\dots,v(x)\}$ and $\hi(x)=\max\{v(x),\dots,v(n-1)\}$.
A cell $(x,j)$ lies in $\Gamma_v$ iff some position $\le x$ holds a value $\le j$ and some position $\ge x$ holds a value $\ge j$.
This description shows $\Gamma_{v^{-1}}=\Gamma_v^{\mathsf T}$ and $\Gamma_{w_0vw_0}=$ the rotation of $\Gamma_v$, for every $v$.
We call a cell \emph{in band} if it lies in $\Gamma_v$ and \emph{out of band} otherwise.

\begin{lemma}[upper sets; {\cite[Prop.~4.1]{Sjo07}}]\label{lem:upper}
For every band $B$, $\rook(B)$ is an upper set of the Bruhat order.
\end{lemma}
\begin{proof}
It suffices to treat $\tau=\sigma\cdot(a\ c)$ with $a<c$ and $\sigma(a)<\sigma(c)$, since every $\tau\ge\sigma$ is reached by such steps.
Row $a$ receives $\sigma(c)$, and $\lo(a)\le\sigma(a)<\sigma(c)\le\hi(c)\le\hi(a)$; row $c$ receives $\sigma(a)$, and $\lo(c)\le\lo(a)\le\sigma(a)<\sigma(c)\le\hi(c)$.
\end{proof}

\begin{lemma}[blocking criterion]\label{lem:blocking}
Let $B$ be a band and $\sigma\in\rook(B)$.
Call an inversion $a<c$ of $\sigma$ \emph{blocked} if $\sigma(c)<\lo(a)$ or $\sigma(a)>\hi(c)$.
Then $\sigma$ is a minimal element of $\rook(B)$ iff every inversion of $\sigma$ is blocked.
\end{lemma}
\begin{proof}
For an inversion $a<c$, the permutation $\sigma\cdot(a\ c)$ lies below $\sigma$, and it lies in $\rook(B)$ iff $\sigma(c)\ge\lo(a)$ and $\sigma(a)\le\hi(c)$: the other two conditions, $\sigma(c)\le\hi(a)$ and $\sigma(a)\ge\lo(c)$, follow from $\sigma(c)<\sigma(a)\le\hi(a)$ and $\sigma(a)>\sigma(c)\ge\lo(c)$.
So an unblocked inversion shows that $\sigma$ is not minimal.
Conversely, if $\tau<\sigma$ with $\tau\in\rook(B)$, a maximal chain from $\tau$ to $\sigma$ lies in $\rook(B)$ by Lemma~\ref{lem:upper}, and its top step is $\sigma\cdot(a\ c)$ for an unblocked inversion $a<c$ of $\sigma$.
\end{proof}

We say that $\rook(B)$ is \emph{principal} if it equals an upper interval $[y,w_0]$; by Lemma~\ref{lem:upper} this holds iff $\rook(B)$ has a unique minimal element.

\begin{lemma}[cell sign]\label{lem:cellsign}
Let $\sigma\in S_n$ with $\sigma(r)=j$. Then $\ell(\sigma^{(r)})=\ell(\sigma)-r-j+2\#\{x<r:\sigma(x)<j\}$, so $(-1)^{\ell(\sigma^{(r)})}=(-1)^{\ell(\sigma)+r+j}$.
\end{lemma}
\begin{proof}
With $m=\#\{x<r:\sigma(x)<j\}$, the inversions through position $r$ are $\#\{x<r:\sigma(x)>j\}+\#\{x>r:\sigma(x)<j\}=(r-m)+(j-m)$.
\end{proof}

For a band $B$ and a cell $(r,j)$, deleting row $r$ and column $j$ preserves the comparisons used in Lemma~\ref{lem:blocking}: for a value $\sigma(y)\ne j$, $\sigma(y)<\lo(x)$ iff the re-indexed value is below the re-indexed $\lo(x)$, and likewise for $\hi$.
Hence:

\begin{lemma}\label{lem:delblock}
Let $B$ be a band, $(r,j)$ a cell, and $\sigma\in S_n$ with $\sigma(r)=j$ and $\lo(x)\le\sigma(x)\le\hi(x)$ for $x\ne r$.
Then $\sigma^{(r)}$ is minimal in $\rook(B(r\mid j))$ iff every inversion $x<y$ of $\sigma$ with $x,y\ne r$ is blocked \textup{(}with respect to $\lo,\hi$ of $B$\textup{)}.
\end{lemma}

\subsection{Smooth Kazhdan--Lusztig immanants as band determinants}
For a band $B$ and an $n\times n$ matrix $X$, $X|_B$ is $X$ with the entries outside $B$ replaced by $0$, so that
\[
\det(X|_B)=\sum_{\sigma\in\rook(B)}\sgn(\sigma)\,x_{0,\sigma(0)}\cdots x_{n-1,\sigma(n-1)}.
\]
Write $x_\sigma=\prod_x x_{x,\sigma(x)}$.
We use two facts from the literature.

\begin{lemma}[{\cite[Lemma~3.1]{CSB21}}]\label{lem:csb31}
If $y\in S_m$ avoids $1324$ and $2143$, then for every $m\times m$ matrix $M$
\[
\Imm_y(M)=(-1)^{\ell(y)}\sum_{\tau\ge y}(-1)^{\ell(\tau)}m_\tau .
\]
\end{lemma}
This is~\eqref{eq:defimm} together with $P_{w_0\tau,w_0y}\equiv1$ for $\tau\ge y$, which holds because $P_{x,z}(q)$ is the local intersection cohomology Poincar\'e polynomial of the Schubert variety $X_z$ \cite{KL80} and $X_{w_0y}$ is smooth \cite{LS90}.

\begin{lemma}[{\cite[Cor.~4.19]{CSB21}}]\label{lem:csbpos}
If $y$ avoids $1324$ and $2143$ and $M$ is totally positive, then $\Imm_y(M)>0$. If $M$ is totally nonnegative, $\Imm_y(M)\ge0$ \textup{(}\cite{RS06}, or by density of TP matrices in TNN matrices \cite{Whi52}\textup{)}.
\end{lemma}
(Corollary~4.19 of \cite{CSB21} follows from their Theorem~4.18, which states $(-1)^{\ell(y)}\det(M|_{\Gamma_y})>0$ for $k$-positive $M$ with $k$ the size of the largest square in $\Gamma_y$, together with~\eqref{eq:csb}; a TP matrix is $k$-positive for every $k$.)

\begin{lemma}\label{lem:cofactor}
Let $v\in S_n$ and $(r,j)$ a cell such that $\rook(\Gamma_v(r\mid j))=[y,w_0]$ with $y$ smooth. Then for every $n\times n$ matrix $X$,
\[
\det\bigl((X|_{\Gamma_v})(r\mid j)\bigr)=(-1)^{\ell(y)}\Imm_y\bigl(X(r\mid j)\bigr).
\]
If $\rook(\Gamma_v(r\mid j))=\emptyset$, the left side is $0$.
\end{lemma}
\begin{proof}
$(X|_{\Gamma_v})(r\mid j)=X(r\mid j)|_{\Gamma_v(r\mid j)}$, whose determinant is $\sum_{\tau\in[y,w_0]}\sgn(\tau)\,X(r\mid j)_\tau$; apply Lemma~\ref{lem:csb31}.
\end{proof}

\begin{definition}
For smooth $v$ and a cell $(r,j)$ put $\varepsilon(v;r,j)=(-1)^{\ell(y)}$ if $\rook(\Gamma_v(r\mid j))=[y,w_0]$, and $\varepsilon(v;r,j)=0$ if it is empty.
For positions $i<k$ the \emph{swap sign} is
\[
s(v;i,k)=\varepsilon(v;i,v(k))\,\varepsilon(v;k,v(i))\,(-1)^{i+k+v(i)+v(k)}\in\{0,\pm1\}.
\]
\end{definition}
By Theorem~\ref{thm:principal} below every rook set $\rook(\Gamma_v(r\mid j))$ is empty or principal, so $\varepsilon$ is defined for all cells.
Transposition and rotation preserve $\varepsilon$ (they preserve $\ell$ and map deleted bands to deleted bands).
Transposition maps the pair $(i,k)$ of $v$ to the pair $(v(k),v(i))$ of $v^{-1}$ if $v(i)>v(k)$ (resp.\ $(v(i),v(k))$ if $v(i)<v(k)$) and the swap cells to the swap cells; rotation maps $(i,k)$ to $(n-1-k,n-1-i)$ and exchanges the two swap cells.
Both preserve $s$, inversion status and in-band status of the swap cells.

\section{Principality of single deletions}\label{sec:principal}

\subsection{Minimal elements are smooth}

\begin{lemma}\label{lem:no1324}
Every minimal element $y$ of the rook set of any band avoids $1324$.
\end{lemma}
\begin{proof}
Suppose $a<b<c<d$ with $y(a)<y(c)<y(b)<y(d)$.
The inversion $(b,c)$ is unblocked: $\lo(b)\le\lo(a)\le y(a)<y(c)$ and $y(b)<y(d)\le\hi(d)\le\hi(c)$.
This contradicts Lemma~\ref{lem:blocking}.
\end{proof}

Call a band \emph{crossing} if there are rows $a<b<c<d$ with $\lo(b)<\lo(a)\le\hi(d)<\hi(c)$.

\begin{lemma}\label{lem:no2143}
If $B$ is not crossing, every minimal element $y$ of $\rook(B)$ avoids $2143$.
\end{lemma}
\begin{proof}
Let $a<b<c<d$ with $y(b)<y(a)<y(d)<y(c)$.
The only inversions among these rows are $(a,b)$ and $(c,d)$, and by Lemma~\ref{lem:blocking}, ($y(b)<\lo(a)$ or $y(a)>\hi(b)$) and ($y(d)<\lo(c)$ or $y(c)>\hi(d)$).
Three of the four combinations are impossible:
$y(b)<\lo(a)$ and $y(d)<\lo(c)$ give $\lo(c)>y(d)>y(a)\ge\lo(a)\ge\lo(c)$;
$y(a)>\hi(b)$ and $y(c)>\hi(d)$ give $\hi(b)<y(a)<y(d)\le\hi(d)\le\hi(b)$;
$y(a)>\hi(b)$ and $y(d)<\lo(c)$ give $\hi(b)\ge\hi(c)\ge y(c)>y(a)$.
So $y(b)<\lo(a)$ and $y(c)>\hi(d)$, and $\lo(b)\le y(b)<\lo(a)\le y(a)<y(d)\le\hi(d)<y(c)\le\hi(c)$: a crossing.
\end{proof}

\begin{lemma}\label{lem:noncrossing}
\textup{(i)} If $v$ avoids $2143$, then $\Gamma_v$ is not crossing.
\textup{(ii)} Deleting a row and a column of a non-crossing band gives a non-crossing band.
\end{lemma}
\begin{proof}
(i) Suppose $\lo(b)<\lo(a)\le\hi(d)<\hi(c)$ with $a<b<c<d$.
Let $a'\le a$ with $v(a')=\lo(a)$, $b'\in(a,b]$ with $v(b')=\lo(b)$, $c'\in[c,d)$ with $v(c')=\hi(c)$ and $d'\ge d$ with $v(d')=\hi(d)$.
Then $a'<b'<c'<d'$ and $v(b')<v(a')\le v(d')<v(c')$, and $v(a')=v(d')$ would force $a'=d'$.
So these entries form a $2143$.
(ii) Deletion of column $j$ maps $\lo\mapsto\lo-[\lo>j]$ and $\hi\mapsto\hi-[\hi\ge j]$, both weakly increasing maps, so a crossing after deletion has $\lo(b)<\lo(a)$ and $\hi(d)<\hi(c)$ before it. If $\lo(a)\le\hi(d)$ before deletion, it was a crossing. Otherwise $\lo(a)>\hi(d)$ while $\lo(a)-[\lo(a)>j]\le\hi(d)-[\hi(d)\ge j]$, which forces $\hi(d)<j<\lo(a)=\hi(d)+1$, impossible. Deleting a row clearly preserves non-crossing.
\end{proof}

\begin{corollary}\label{cor:smoothmin}
Let $v$ be smooth and let $I,J$ be sets of rows and columns with $|I|=|J|$. Every minimal element of the rook set of $\Gamma_v$ with the rows $I$ and columns $J$ deleted is smooth; in particular, when this rook set is principal its minimum is smooth.
\end{corollary}

\begin{example}\label{ex:2143}
Smoothness of $v$ cannot be dropped. For $v=1032$ ($=2143$) the deletion $\Gamma_v(1\mid1)$ is the band with rows $[1,2],[0,2],[0,1]$, whose rook set has the two minimal elements $120$ and $201$.
\end{example}

\subsection{One-sided bands}

\begin{lemma}\label{lem:onesided}
Let $B$ be a band with $\lo\equiv0$ or with $\hi\equiv n-1$. Then $\rook(B)$ is empty or principal. If $\hi\equiv n-1$, the minimum is the greedy placement: row $0,1,\dots$ in turn takes the smallest unused value $\ge\lo(x)$.
\end{lemma}
\begin{proof}
Let $\hi\equiv n-1$ and induct on $n$. Then an inversion $a<c$ of $\sigma\in\rook(B)$ is blocked iff $\sigma(c)<\lo(a)$.
If a minimal $\sigma$ had $\sigma(0)>\lo(0)$, the row $c$ with $\sigma(c)=\lo(0)$ would give the unblocked inversion $(0,c)$. So $\sigma(0)=\lo(0)$, and by Lemma~\ref{lem:delblock} $\sigma^{(0)}$ is minimal in $\rook(B(0\mid\lo(0)))$, again a band with $\hi$ constant equal to the largest column. By induction every minimal element of $\rook(B)$ is the greedy placement; so there is at most one, and $\rook(B)$ is empty or principal. The case $\lo\equiv0$ is the $180^\circ$ rotation.
\end{proof}

Deletions preserve the hypotheses ($\lo\equiv0$ stays $\equiv0$, $\hi\equiv n-1$ becomes $\equiv n-2$).
If $v(0)=0$ then $\Gamma_v$ has $\lo\equiv0$, and if $v(n-1)=n-1$ then $\hi\equiv n-1$; we call such $v$ \emph{one-sided}.

\begin{lemma}\label{lem:greedyv}
If $v$ is smooth and one-sided, then $\rook(\Gamma_v)=[v,w_0]$, and every $\rook(\Gamma_v(r\mid j))$ is empty or principal.
\end{lemma}
\begin{proof}
The second claim is Lemma~\ref{lem:onesided}. For the first, let $v(n-1)=n-1$ (the other case is the rotation) and suppose the greedy placement agrees with $v$ in rows $<k$.
If $v(k)=\lo(k)$, the greedy choice in row $k$ is $v(k)$.
Otherwise $\lo(k)=v(a)$ for some $a<k$, and an unused value $x$ with $\lo(k)<x<v(k)$ would sit at a position $m>k$, $m\ne n-1$; then the entries at positions $a,k,m,n-1$ form a $1324$.
So the greedy placement is $v$, and $\rook(\Gamma_v)=[v,w_0]$.
\end{proof}

\subsection{Peels}

\begin{lemma}[peel lemma]\label{lem:peel}
Let $B$ be a band on an $n\times n$ board, and suppose column $0$ meets a nonempty final segment of rows $[t,n-1]$ and that these rows are identical \textup{(}equal intervals\textup{)}. Let $B''$ be $B$ with column $0$ and one row of the segment deleted \textup{(}the result does not depend on the row\textup{)}. Then
\[
\rook(B)=\{\ins_q(\tau):q\in[t,n-1],\ \tau\in\rook(B'')\},
\]
where $\ins_q(\tau)$ inserts the value $0$ at position $q$ and raises the other values by one.
If $\rook(B'')=[y'',w_0]$ then $\rook(B)=[\ins_t(y''),w_0]$ and $\ell(\ins_t(y''))=\ell(y'')+t$; if $\rook(B'')=\emptyset$ then $\rook(B)=\emptyset$.
If column $0$ meets no row, $\rook(B)=\emptyset$.
\end{lemma}
\begin{proof}
The first claim holds because the rows of the segment are identical: deleting the cell $(q,0)$ of $\sigma\in\rook(B)$ leaves a placement of $B''$, and conversely.
Each $\ins_q$ is order preserving (its rank function is that of $\tau$ shifted, plus a constant), and $\ins_{q+1}(\tau)=\ins_q(\tau)\cdot(q\ q{+}1)$ lies one step above $\ins_q(\tau)$.
So every element of $\rook(B)$ lies above $\ins_t(y'')$, and $\rook(B)$, an upper set containing $\ins_t(y'')$, equals $[\ins_t(y''),w_0]$. Inserting $0$ at position $t$ creates $t$ inversions.
\end{proof}

By transposition and rotation there are four versions:
\begin{itemize}[leftmargin=1.5em]
\item \emph{column-$0$ type}: as stated; the value $0$ is inserted at the \emph{first} row $t$ of the segment, adding $t$ inversions;
\item \emph{row-$0$ type}: row $0$ meets a final segment $[t,n-1]$ of identical columns; the entry $(0,t)$ is inserted, adding $t$ inversions;
\item \emph{last-column type}: the last column meets an initial segment $[0,t]$ of identical rows; the value $n-1$ is inserted at the \emph{last} row $t$ of the segment, adding $n-1-t$ inversions;
\item \emph{last-row type}: the last row meets an initial segment $[0,t]$ of identical columns; the entry $(n-1,t)$ is inserted, adding $n-1-t$ inversions.
\end{itemize}

\begin{definition}[the four peels of $v$]\label{def:peels}
Let $v\in S_n$ be smooth, $d=v^{-1}(0)$, $e=v^{-1}(n-1)$, $p=v(0)$, $q=v(n-1)$. We say that
\begin{itemize}[leftmargin=1.5em]
\item $\Cz$ is available if $v$ is increasing on $[d,n-1]$; its fibre is $v^{(d)}$;
\item $\Rz$ is available if the values $p,p+1,\dots,n-1$ occur at increasing positions; its fibre is $v^{(0)}$;
\item $\Cn$ is available if $v$ is increasing on $[0,e]$; its fibre is $v^{(e)}$;
\item $\Rn$ is available if the values $0,1,\dots,q$ occur at increasing positions; its fibre is $v^{(n-1)}$.
\end{itemize}
$\Rz$, $\Cn$, $\Rn$ are $\Cz$ for $v^{-1}$, $w_0vw_0$ and $(w_0vw_0)^{-1}$ respectively.
\end{definition}

\begin{lemma}[peel identifications]\label{lem:peelid}
Let $v$ be smooth.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The rows of $\Gamma_v$ meeting column $0$ are $[d,n-1]$, and they are identical iff $\Cz$ is available.
\item If $\Cz$ is available, then $\Gamma_v$ with column $0$ and any row of $[d,n-1]$ deleted equals $\Gamma_{v^{(d)}}$.
\end{enumerate}
The analogous statements hold for $\Rz$ \textup{(}row $0$, columns $[p,n-1]$, fibre $\Gamma_{v^{(0)}}$\textup{)}, $\Cn$ \textup{(}column $n-1$, rows $[0,e]$, fibre $\Gamma_{v^{(e)}}$\textup{)} and $\Rn$ \textup{(}row $n-1$, columns $[0,q]$, fibre $\Gamma_{v^{(n-1)}}$\textup{)}.
\end{lemma}
\begin{proof}
(i) $\lo(x)=0$ iff $x\ge d$. The rows $[d,n-1]$ are identical iff $\hi$ is constant there, i.e.\ iff $v(n-1)=\max v[d..n-1]$. If $v$ is not increasing on $[d,n-1]$, some $d<k<l$ have $v(k)>v(l)$; then $l\ne n-1$ when $v(n-1)$ is the maximum, and the entries at $d,k,l,n-1$ form a $1324$. So for smooth $v$ the condition is equivalent to $\Cz$.
(ii) Under $\Cz$ the value $1$ sits at a position $\le d+1$, so $v^{(d)}$ has prefix minimum $0$ from position $d$ on; for $x<d$ the prefix minima and for all $x$ the suffix maxima of $v^{(d)}$ are those of $v$ lowered by one (no maximum is $0$). This is exactly the band $\Gamma_v$ minus column $0$ minus a row of the identical block.
The other three cases follow by applying (i), (ii) to $v^{-1}$, $w_0vw_0$ and $(w_0vw_0)^{-1}$.
\end{proof}

So when a peel is available, Lemma~\ref{lem:peel} applies to $\Gamma_v$ with fibre $\Gamma$ of the fibre permutation.

\begin{lemma}[Gasharov-type lemma; cf.\ \cite{Gas98}]\label{lem:gasharov}
If $v$ is smooth, then $\Cz$ or $\Rn$ is available, and $\Rz$ or $\Cn$ is available.
\end{lemma}
\begin{proof}
Suppose neither $\Cz$ nor $\Rn$ is available; let $d=v^{-1}(0)$, $q=v(n-1)$.
As $\Rn$ fails there are values $x<y\le q$ with $\pos(y)<\pos(x)$, and $y\ne q$ since $q$ sits last.
If $d<\pos(y)$ then the entries at $d,\pos(y),\pos(x),n-1$ (values $0,y,x,q$) form a $1324$; so $\pos(y)<d$.
As $\Cz$ fails there are $d<k<l$ with $v(k)>v(l)$.
If $v(l)>y$, the entries at $\pos(y),d,k,l$ form a $2143$; so $v(l)<y<q$ and $l\ne n-1$.
If $v(k)<q$, the entries at $d,k,l,n-1$ form a $1324$; so $v(k)>q$.
Then the entries at $\pos(y),d,k,n-1$ (values $y,0,v(k),q$) form a $2143$, a contradiction.
The second claim is the first for $v^{-1}$, because $\Cz(v^{-1})=\Rz(v)$ and $\Rn(v^{-1})=\Cn(v)$.
\end{proof}

\subsection{Good cells and the corner cell}

\begin{definition}
A cell $(r,j)$ is \emph{good} for the peel $\Cz$ unless $j=0$ and $r<d$; for $\Rz$ unless $r=0$ and $j<p$; for $\Cn$ unless $j=n-1$ and $r>e$; for $\Rn$ unless $r=n-1$ and $j>q$.
\end{definition}

\begin{lemma}\label{lem:goodcell}
Let $\Cz$ be available for $v$ and let $(r,j)$ be good for it.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $j\ne0$ and $r<d$, then column $0$ of $\Gamma_v(r\mid j)$ meets the identical rows $[d-1,n-2]$, the column-$0$ peel applies with fibre $\Gamma_{v^{(d)}}(r\mid j-1)$, and the value $0$ is inserted at position $d-1$.
\item If $j\ne0$ and $r\ge d$, then column $0$ of $\Gamma_v(r\mid j)$ meets the identical rows coming from $[d,n-1]\setminus\{r\}$ \textup{(}the first of them has index $d$\textup{)}; if there are none, $\rook(\Gamma_v(r\mid j))=\emptyset$; otherwise the fibre is $\Gamma_{v^{(d)}}(r'\mid j-1)$ for any of these rows $r'$ \textup{(}re-indexed\textup{)}, and $0$ is inserted at position $d$.
\item If $j=0$ and $r\ge d$, then $\Gamma_v(r\mid0)=\Gamma_{v^{(d)}}$.
\end{enumerate}
In particular, if $\rook$ of the fibre is $[y'',w_0]$, then $\rook(\Gamma_v(r\mid j))=[y,w_0]$ with $\ell(y)=\ell(y'')+t$, $t=d-[r<d]$, in cases \textup{(a), (b)}.
The analogous statements hold for $\Rz,\Cn,\Rn$ by symmetry; for $\Cn$ and $\Rn$ the value $n-1$ \textup{(}resp.\ the entry in the last row\textup{)} is inserted at the last block position $t$ and adds $m-1-t$ inversions on an $m\times m$ board.
\end{lemma}
\begin{proof}
Deleting a row $r$ and a column $j\ne0$ keeps column $0$ and keeps the rows of the block identical; Lemma~\ref{lem:peelid}(ii) identifies the fibre. In (b) the block rows $[d,n-1]$ are identical, so deleting $r$ or another block row gives the same region. (c) is Lemma~\ref{lem:peelid}(ii) with the row $r$ of the block.
\end{proof}

The bad cells of the four peels are $\{(r,0):r<d\}$, $\{(0,j):j<p\}$, $\{(r,n-1):r>e\}$ and $\{(n-1,j):j>q\}$.
A ``near'' peel ($\Cz$ or $\Rz$) and a ``far'' peel ($\Cn$ or $\Rn$) have disjoint bad sets; the bad sets of $\Cz$ and $\Rz$ meet only in $(0,0)$, those of $\Cn$ and $\Rn$ only in $(n-1,n-1)$.
By Lemma~\ref{lem:gasharov} the set of available peels contains a near--far pair, or is $\{\Cz,\Rz\}$, or is $\{\Cn,\Rn\}$.
This leaves one cell to treat.

\begin{lemma}[the corner cell]\label{lem:corner}
Let $v\in S_n$ be smooth with $v(0)\ne0$, $v(n-1)\ne n-1$, and suppose neither $\Cn$ nor $\Rn$ is available \textup{(}the \emph{corner class}; then $\Cz$ and $\Rz$ are available\textup{)}. Let $R=\Gamma_v(0\mid0)$ and $w=v^{(0)}=\std(v(1),\dots,v(n-1))$. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $e<d$, $e\ge1$ \textup{(}so $d\ge2$\textup{)}, every value $\ge p$ sits at a position $\le e$, and $v(n-1)<p$.
\item \textup{(B)} If $v(1)>p$, or every value $\ge v(1)$ sits at a position $\le e$, then the columns of $R$ meeting its row $0$ \textup{(}original row $1$\textup{)} form a final segment of identical columns, starting at index $\lo(1)-1$; the row-$0$ peel of $R$ has fibre $\Gamma_w(0\mid0)$ and adds $\lo(1)-1$ inversions.
\item \textup{($\neg$B)} Otherwise $v(x)>v(1)$ for all $x\in(1,e]$; the rows of $R$ meeting its last column are the original rows $[1,e]$, they are identical, and the last-column peel of $R$ has fibre $\Gamma_w(0\mid0)$ and adds $n-1-e$ inversions.
\end{enumerate}
Hence $\rook(R)$ is empty or principal whenever $\rook(\Gamma_w(0\mid0))$ is.
\end{lemma}
\begin{proof}
(i) If $e>d$, $\Cz$ puts $n-1$ at the end, contradicting $v(n-1)\ne n-1$; so $e<d$. $\Rz$ puts the values $\ge p$ at increasing positions ending with $n-1$ at $e$, so they all sit at positions $\le e$ and $v(n-1)<p$. If $e=0$, $\Cn$ would be available. So $e\ge1$, and $d>e\ge 1$; in particular $v(1)\ne0$ and $\lo(1)\ge1$.

(ii) The rows of $R$ are the original rows $x\ge1$, and $\hi(1)=n-1$ because $e\ge1$. A column $c\ge\lo(1)$ meets the original rows $x\ge1$ with $\hi(x)\ge c$ (their left ends are $\le\lo(1)\le c$), i.e.\ the rows $[1,\text{last position of a value}\ge c]$. These sets agree for all $c\in[\lo(1),n-1]$ iff every value $\ge\lo(1)$ sits at a position $\le e$. If $v(1)>p$ then $\lo(1)=p$ and this is (i); otherwise $\lo(1)=v(1)$ and it is the hypothesis. The fibre deletes row $1$ and one block column; choosing the original column $n-1$, it is $\Gamma_v$ minus rows $\{0,1\}$ and columns $\{0,n-1\}$. By Lemma~\ref{lem:peelid} for $\Rz$ (column $n-1$ is a block column), $\Gamma_v$ minus row $0$ and column $n-1$ is $\Gamma_w$, in which the original row $1$ and column $0$ are row $0$ and column $0$ (as $p>0$). So the fibre is $\Gamma_w(0\mid0)$. The first block column of $R$ has index $\lo(1)-1$.

(iii) Now $v(1)<p$ and some value $c>v(1)$ sits at a position $>e$. If $v(x)<v(1)$ for some $x\in(1,e)$, the entries at $1,x,e,\pos(c)$ (values $v(1),v(x),n-1,c$) form a $2143$; and $v(e)=n-1$. So $\lo\equiv v(1)$ on $[1,e]$. The rows meeting column $n-1$ are those with $\hi=n-1$, i.e.\ the original rows $[1,e]$ of $R$, all with interval $[v(1),n-1]$. They are rows $[0,e-1]$ of $R$, so the last-column peel inserts at position $e-1$ of an $(n-1)\times(n-1)$ board, adding $n-1-e$ inversions. Deleting the original row $1$ and column $n-1$ gives again $\Gamma_w(0\mid0)$.
\end{proof}

\subsection{The principality theorem}

\begin{theorem}\label{thm:principal}
Let $v\in S_n$ avoid $1324$ and $2143$. Then $\rook(\Gamma_v)=[v,w_0]$, and for every cell $(r,j)$ the set $\rook(\Gamma_v(r\mid j))$ is empty or equal to $[y,w_0]$ with $y\in S_{n-1}$ avoiding $1324$ and $2143$.
\end{theorem}
\begin{proof}
Induction on $n$; $n\le2$ is clear. Smoothness of the minima is Corollary~\ref{cor:smoothmin}. One-sided $v$ are covered by Lemma~\ref{lem:greedyv}.

Let $v$ be not one-sided. If a peel is available, Lemma~\ref{lem:peel} with Lemma~\ref{lem:peelid} gives $\rook(\Gamma_v)=[\ins(v''),w_0]$ with $v''$ the fibre, by induction; the inserted permutation is $v$ itself (e.g.\ for $\Cz$, inserting $0$ at position $d$ into $v^{(d)}$). A peel is available by Lemma~\ref{lem:gasharov}.

Let $(r,j)$ be a cell. If $(r,j)$ is good for some available peel, Lemma~\ref{lem:goodcell} reduces $\rook(\Gamma_v(r\mid j))$ to the rook set of a single deletion of $\Gamma_{v''}$, or of $\Gamma_{v''}$ itself, for a smooth $v''\in S_{n-1}$, which is empty or principal by induction; Lemma~\ref{lem:peel} transfers this.
By the remarks before Lemma~\ref{lem:corner}, the only cells that are bad for every available peel are $(0,0)$ when the available set is $\{\Cz,\Rz\}$, and $(n-1,n-1)$ when it is $\{\Cn,\Rn\}$. In the first case $v$ is in the corner class, and Lemma~\ref{lem:corner} reduces $(0,0)$ to $\Gamma_w(0\mid0)$, principal or empty by induction. The second case is its rotation.
\end{proof}

\begin{remark}[in-band cells via geometry]\label{rem:geometry}
For cells $(r,j)\in\Gamma_v$ there is a geometric argument, which we sketch and do not use.
Put $w=w_0v$, a smooth element; $\sigma\mapsto w_0\sigma$ maps $[v,w_0]$ onto $[e,w]$ and the slice $\{\sigma(r)=j\}$ onto $\{\tau(r)=n-1-j\}$.
The set $\{\tau:\tau(r)=c\}$ is a coset $W'\tau_0$ of the stabiliser $W'=\mathrm{Stab}(c)$ acting on values.
For a cocharacter with centraliser $G'=GL_{n-1}\times GL_1$, the fixed locus of the flag variety is a disjoint union of copies of $G'/B'$ indexed by these cosets \cite[Thm.~10]{BB03}.
The fixed locus of a torus acting on the smooth variety $X_w$ is smooth \cite{Ive72}, so each piece $X_w\cap F$ is smooth, closed and stable under the Borel subgroup $B\cap G'$ of $G'$; its components are projective and stable, so all contain the unique fixed point of that Borel in $F$, hence $X_w\cap F$ is connected, irreducible, and the closure of one orbit. Since closure implies Bruhat order, the slice $[e,w]\cap W'\tau_0$ has a unique maximum, i.e.\ $\rook(\Gamma_v(r\mid j))$ is principal. This argument does not reach out-of-band cells, which are not slices of $[v,w_0]$; these are the cells needed for the inversion pairs below.
\end{remark}

\subsection{\texorpdfstring{Double deletions at $v$-cells}{Double deletions at v-cells}}

\begin{corollary}\label{cor:vcells}
Let $v$ be smooth and $i\ne k$ positions. Then
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\{\sigma^{(i)}:\sigma\ge v,\ \sigma(i)=v(i)\}=\rook(\Gamma_v(i\mid v(i)))=[v^{(i)},w_0]$;
\item $\{\sigma^{(ik)}:\sigma\ge v,\ \sigma(i)=v(i),\ \sigma(k)=v(k)\}=[v^{(ik)},w_0]$.
\end{enumerate}
\end{corollary}
\begin{proof}
(i) The first equality is $\rook(\Gamma_v)=[v,w_0]$. By Theorem~\ref{thm:principal} the set is $[y,w_0]$; it contains $v^{(i)}$, and $v^{(i)}$ is minimal by Lemma~\ref{lem:delblock}, because every inversion of $v=\min\rook(\Gamma_v)$ is blocked (Lemma~\ref{lem:blocking}). So $y=v^{(i)}$.
(ii) Put $v'=v^{(i)}$ and let $k'$ be the position of $k$ after deleting $i$, so that $v'(k')$ is the image of $v(k)$. By (i), the set $\{\sigma^{(i)}:\sigma\ge v,\sigma(i)=v(i)\}$ equals $[v',w_0]=\rook(\Gamma_{v'})$ (Theorem~\ref{thm:principal} for the smooth $v'$). Its elements $\tau$ with $\tau(k')=v'(k')$ are the images of the $\sigma$ in (ii), and by (i) for $v'$ at the cell $(k',v'(k'))$ their flattenings form $[v'^{(k')},w_0]=[v^{(ik)},w_0]$.
\end{proof}

\subsection{Transfer of the swap sign along good peels}\label{ssec:transfer}

For an inversion $i<k$ of $v$ write $A=v(k)<B=v(i)$, so that the swap cells are $(i,A)$ and $(k,B)$.
Comparing with the bad cells: $\Cz$ is bad for one of them iff $A=0$ (then $k=d$ and $(i,0)$ with $i<d$ is bad; $B=0$ cannot occur); $\Rz$ iff $i=0$; $\Cn$ iff $B=n-1$; $\Rn$ iff $k=n-1$.
We call a peel \emph{good for the pair} if it is good for both swap cells.

\begin{lemma}[transfer]\label{lem:transfer}
Let $v$ be smooth, $i<k$ an inversion, and $P$ an available peel that is good for the pair. Define the fibre pair $(v';i',k')$ by: $\Cz$: $v'=v^{(d)}$, $i'=i-[i>d]$, $k'=k-[k>d]$; $\Rz$: $v'=v^{(0)}$, $(i',k')=(i-1,k-1)$; $\Cn$: $v'=v^{(e)}$, $i'=i-[i>e]$, $k'=k-[k>e]$; $\Rn$: $v'=v^{(n-1)}$, $(i',k')=(i,k)$. Then $(i',k')$ is an inversion of $v'$, and:
\begin{enumerate}[label=\textup{(\roman*)}]
\item each swap cell of $(v;i,k)$ is empty iff the corresponding swap cell of $(v';i',k')$ is empty;
\item each swap cell of $(v;i,k)$ is in band iff the corresponding one is;
\item $s(v;i,k)=s(v';i',k')$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $P=\Cz$, so $A\ne0$. If $i>d$ then $k>i>d$ and $v$ is increasing on $[d,n-1]$, so $(i,k)$ would be a non-inversion; $i=d$ gives $B=0<A$. Hence $i<d$, and $k\ne d$.
The cell $(i,A)$ has $i<d$, $A\ne0$: Lemma~\ref{lem:goodcell}(a) gives fibre $\Gamma_{v'}(i\mid A-1)$ and insertion at position $d-1$.
The cell $(k,B)$ has $B\ne0$: by Lemma~\ref{lem:goodcell}(a) or (b), its fibre is $\Gamma_{v'}(k'\mid B-1)$ (when $k>d$, deleting the block rows $k$ and $d$ gives the same region as deleting $k$ and any other block row) and the insertion position is $d-[k<d]$. In both cases the block is nonempty (it contains row $d$, or the rows $[d,n-1]$), so emptiness transfers by Lemma~\ref{lem:peel}. Since $v'(i')=B-1$ and $v'(k')=A-1$, these are the swap cells of $(v';i',k')$, and $(i',k')$ is an inversion.
The two insertions multiply the $\varepsilon$'s by $(-1)^{(d-1)+(d-[k<d])}=(-1)^{[k>d]}$, while $(-1)^{i+k+A+B}$ changes to $(-1)^{i+k-[k>d]+A+B-2}$, by the same factor. So $s$ is preserved.
For (ii), $(i,A)$ is in band iff some $x<i$ has $v(x)<A$, and $(k,B)$ iff some $x>k$ has $v(x)>B$. The deleted entry $(d,0)$ is never such a witness ($d>i$, and $0>B$ is impossible), and all other comparisons are preserved.
The other peels follow by symmetry: $\Rz$ for $v$ is $\Cz$ for $v^{-1}$ with the pair $(A,B)$, and $\Cn$, $\Rn$ are $\Cz$, $\Rz$ for $w_0vw_0$ with the pair $(n-1-k,n-1-i)$; the goodness conditions correspond ($\Cz(v^{-1})$ is good iff $v^{-1}(B)=i\ne0$; $\Cz(w_0vw_0)$ is good iff $v(i)\ne n-1$; $\Rz(w_0vw_0)$ is good iff $n-1-k\ne0$).
\end{proof}

\section{Minimum certificates: non-inversions and one-in-band inversions}\label{sec:cert}

\begin{lemma}[minimum certificate]\label{lem:cert}
Let $v$ be smooth, $(r,j)$ a cell, and $\sigma\in S_n$ with $\sigma(r)=j$ and $\lo(x)\le\sigma(x)\le\hi(x)$ for all $x\ne r$ \textup{(}$\lo,\hi$ of $\Gamma_v$\textup{)}. If every inversion $x<y$ of $\sigma$ with $x,y\ne r$ is blocked, then $\rook(\Gamma_v(r\mid j))=[\sigma^{(r)},w_0]$ and $\varepsilon(v;r,j)=(-1)^{\ell(\sigma)+r+j}$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:delblock}, $\sigma^{(r)}$ is minimal in $\rook(\Gamma_v(r\mid j))$, which is principal by Theorem~\ref{thm:principal}; a minimal element of a principal upper set is its minimum. The sign is Lemma~\ref{lem:cellsign}.
\end{proof}

Two facts are used repeatedly: every inversion of $v$ itself is blocked (Lemma~\ref{lem:blocking}, since $v=\min\rook(\Gamma_v)$), and the $180^\circ$ rotation preserves blocking (an inversion $x<y$ of $\sigma$ becomes the inversion $n-1-y<n-1-x$ of $w_0\sigma w_0$, and the two blocking conditions are exchanged).

\begin{lemma}[moving one entry along a chain]\label{lem:move}
Let $v$ be smooth, $C$ a set of positions, and $\sigma\in S_n$ with $\sigma=v$ off $C$. Let $e,f\in C$ with $\sigma(e)=v(f)$, and let $q\notin C$. Each of the following conditions implies that every inversion of $\sigma$ formed by $e$ and $q$ is blocked.
\begin{itemize}[leftmargin=1.5em]
\item[\textup{(FU)}] \emph{forward-up:} $e<f$, $v(e)<v(f)$, and no position $q'\notin C$ has $e<q'<f$ and $v(e)<v(q')<v(f)$;
\item[\textup{(BD)}] \emph{backward-down:} $f<e$, $v(f)<v(e)$, and no position $q'\notin C$ has $f<q'<e$ and $v(f)<v(q')<v(e)$.
\end{itemize}
\end{lemma}
\begin{proof}
(FU), case $q<e$. The pair is an inversion of $\sigma$ iff $v(q)>v(f)$; then also $v(q)>v(e)$, an inversion of $v$, so $v(e)<\lo(q)$ or $v(q)>\hi(e)$. Suppose the $\sigma$-inversion is not blocked: $v(f)\ge\lo(q)$ and $v(q)\le\hi(e)$. Then $v(e)<\lo(q)\le v(f)$, so some $r<q$ has $v(e)<v(r)<v(f)$ ($r\ne q$ as $v(q)>v(f)$, and $r\ne f$ as $f>q$). And some $z>e$ has $v(z)>v(q)$; $z\ne f$ since $v(f)<v(q)$. If $z>f$, the entries at $r,q,f,z$ (values $v(r)<v(f)<v(q)<v(z)$) form a $1324$. If $e<z<f$, the entries at $r,e,z,f$ (with $v(e)<v(r)<v(f)<v(z)$) form a $2143$.

(FU), case $q>e$. The pair is an inversion iff $v(q)<v(f)$. If $v(q)<v(e)$, it is an inversion of $v$, blocked by $v(q)<\lo(e)$ or by $v(e)>\hi(q)$, and the latter gives $v(f)>\hi(q)$. Otherwise $v(e)<v(q)<v(f)$, so $q>f$ by hypothesis. If some $z\ge q$ had $v(z)>v(f)$ then $z>q$ and the entries at $e,f,q,z$ form a $1324$; hence $v(f)>\hi(q)$, and the inversion is blocked.

(BD) is (FU) for $w_0vw_0$.
\end{proof}

\subsection{Non-inversions}

\begin{theorem}\label{thm:noninv}
Let $v$ be smooth and $i<k$ with $A:=v(i)<B:=v(k)$. Let $X=\{x\in(i,k):A<v(x)<B\}=\{x_1<\dots<x_m\}$. Then $v$ is increasing on $X$. Define $\sigma_C$ and $\sigma_D$ to agree with $v$ off $\{i\}\cup X\cup\{k\}$ and
\begin{align*}
&\sigma_C(i)=B,\quad \sigma_C(x_1)=A,\quad\sigma_C(x_t)=v(x_{t-1})\ (2\le t\le m),\quad \sigma_C(k)=v(x_m),\\
&\sigma_D(k)=A,\quad \sigma_D(x_m)=B,\quad\sigma_D(x_t)=v(x_{t+1})\ (1\le t<m),\quad \sigma_D(i)=v(x_1)
\end{align*}
\textup{(}for $m=0$ both are $v\cdot(i\ k)$\textup{)}. Then
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\rook(\Gamma_v(i\mid B))=[\sigma_C^{(i)},w_0]$ and $\rook(\Gamma_v(k\mid A))=[\sigma_D^{(k)},w_0]$; in particular both swap cells are nonempty;
\item $\ell(\sigma_C)=\ell(\sigma_D)=\ell(v)+m+1$;
\item $\varepsilon(v;i,B)=(-1)^{\ell(v)+m+1+i+B}$ and $\varepsilon(v;k,A)=(-1)^{\ell(v)+m+1+k+A}$; hence $s(v;i,k)=+1$.
\end{enumerate}
\end{theorem}
\begin{proof}
If $x<x'$ in $X$ had $v(x)>v(x')$, the entries at $i,x,x',k$ would form a $1324$.

\emph{$\sigma_C\ge v$.} Put $x_0=i$, $x_{m+1}=k$. For a cut after position $x\in[x_t,x_{t+1})$, the values of $\sigma_C$ in positions $\le x$ are those of $v$ with $v(x_t)$ replaced by $B>v(x_t)$; for cuts before $i$ or after $k$ nothing changes. So each sorted prefix of $\sigma_C$ dominates that of $v$, and $\sigma_C\in[v,w_0]=\rook(\Gamma_v)$; in particular its rows $\ne i$ lie in $\Gamma_v$, and $\sigma_C(i)=B$.

\emph{Blocking} (Lemma~\ref{lem:cert} with $r=i$, $C=\{i\}\cup X\cup\{k\}$). Each of $x_1,\dots,x_m,k$ receives the value of its predecessor $f$ in the chain $i,x_1,\dots,x_m,k$, with $f$ earlier and $v(f)$ smaller: backward-down. A position $q'\notin C$ in the rectangle $(x_{t-1},x_t)\times(v(x_{t-1}),v(x_t))$ would lie in $(i,k)$ with value in $(A,B)$, i.e.\ in $X$. So Lemma~\ref{lem:move} blocks every inversion between a chain position $\ne i$ and a non-chain position. The chain positions $x_1<\dots<x_m<k$ carry $A<v(x_1)<\dots<v(x_m)$, with no inversion. Pairs of non-chain positions are inversions of $v$, which are blocked.

\emph{$\sigma_D$.} The rotation maps $(v;i,k)$ to the non-inversion $(w_0vw_0;n-1-k,n-1-i)$ and the cell $(k,A)$ to its first swap cell; the permutation $\sigma_C$ of the rotated pair is the rotation of $\sigma_D$.

\emph{Lengths.} $\sigma_C=v$ composed with an $(m+2)$-cycle on $C$. A non-chain position $q$ either lies outside $[i,k]$, on one side of all of $C$, or lies in $(i,k)$ with $v(q)\notin[A,B]$; in both cases its inversions with $C$ do not depend on how the values $A,v(x_1),\dots,v(x_m),B$ are distributed over $C$. Inside $C$, $v$ is increasing and $\sigma_C$ is a rotation by one step, with $m+1$ inversions. The same holds for $\sigma_D$. The signs follow from Lemma~\ref{lem:cert}.
\end{proof}

\begin{remark}
Theorem~\ref{thm:noninv} contains the $\mathrm{SL}'$ pair $(0,v^{-1}(n-1))$. Both swap cells of a non-inversion lie in $\Gamma_v$, and $v\cdot(i\ k)$ lies in both slices, so non-emptiness is immediate; the content is the explicit minimum and its parity. The re-inserted minimum is $v$ composed with a single cycle; this holds for every nonempty cell of every smooth $v$ with $n\le9$ [numerical], but we do not use it.
\end{remark}

\subsection{Inversions with one swap cell in the band}

For an inversion $i<k$ write $A=v(k)<B=v(i)$. Then $(i,A)\in\Gamma_v$ iff some $x<i$ has $v(x)<A$, and $(k,B)\in\Gamma_v$ iff some $x>k$ has $v(x)>B$.

\begin{lemma}\label{lem:notboth}
For smooth $v$ the two swap cells of an inversion are never both in the band.
\end{lemma}
\begin{proof}
Otherwise $x<i<k<x'$ with $v(x)<A<B<v(x')$, and the entries at $x,i,k,x'$ form a $1324$.
\end{proof}

By rotation it suffices to treat the case where $(i,A)$ is in the band and $(k,B)$ is not. Set
\begin{align*}
p&:=\max\{x<i:v(x)<A\},\qquad c:=v(p),\\
L&:=\{z\in(p,i):A<v(z)<B\}=\{\ell_1<\dots<\ell_\lambda\},\\
M&:=\{z\in(i,k):c<v(z)<A\}=\{\mu_1<\dots<\mu_\kappa\}.
\end{align*}
Write $x\into y$ for ``$\sigma(x)=v(y)$''. Let $\pi_1$ and $\pi_2$ agree with $v$ off the following cycles:
\begin{align*}
\pi_1:&\quad i\into k\into\mu_\kappa\into\dots\into\mu_1\into p\into\ell_1\into\dots\into\ell_\lambda\into i,\\
\pi_2:&\quad k\into i\into\ell_\lambda\into\dots\into\ell_1\into\mu_1\into\dots\into\mu_\kappa\into k.
\end{align*}
(So $\pi_1(i)=A$, $\pi_1(\mu_1)=c$, $\pi_1(\ell_\lambda)=B$, and $\pi_2(k)=B$, $\pi_2(\mu_\kappa)=A$; empty runs are skipped, e.g.\ $p\into i$ if $\lambda=0$, and $\ell_1\into k$, or $i\into k$, if $\kappa=0$.)
The cycles have lengths $\lambda+\kappa+3$ and $\lambda+\kappa+2$.

\begin{theorem}\label{thm:onein}
In this situation $\rook(\Gamma_v(i\mid A))=[\pi_1^{(i)},w_0]$ and $\rook(\Gamma_v(k\mid B))=[\pi_2^{(k)},w_0]$; both swap cells are nonempty;
\[
\varepsilon(v;i,A)=(-1)^{\ell(v)+\lambda+\kappa+i+A},\qquad \varepsilon(v;k,B)=(-1)^{\ell(v)+\lambda+\kappa+1+k+B},
\]
and $s(v;i,k)=-1$. The case with $(k,B)$ in the band follows by rotation.
\end{theorem}
\begin{proof}
\emph{Facts.}
(a) No position in $(p,i)$ has a value $<A$ (maximality of $p$).
(b) $L$ and $M$ are increasing: a decreasing pair in $L$ forms a $1324$ with $p$ and $i$, a decreasing pair in $M$ a $1324$ with $p$ and $k$.
(c) All values at positions $\ge k$ are $<B$ (as $(k,B)\notin\Gamma_v$).
(d) Let $u^*=v(\ell_1)$ if $\lambda\ge1$ and $u^*=B$ otherwise, and $y_0=\mu_1$ if $\kappa\ge1$ and $y_0=k$ otherwise. Then every $z\ge y_0$ has $v(z)<u^*$: otherwise $z>y_0$ and the entries at $p$, $\ell_1$ (or $i$), $y_0$, $z$ form a $1324$, since $c<v(y_0)\le A<u^*<v(z)$.

\emph{Membership.} Along the chain $p<\ell_1<\dots<\ell_\lambda<i<\mu_1<\dots<\mu_\kappa<k$, the prefix values of $\pi_1$ are those of $v$ with $c$ replaced by a larger value (cuts in $[p,i)$: by $v(\ell_{t+1})$, or $B$), with $c$ replaced by $A$ (cuts in $[i,\mu_1)$), or with $v(\mu_t)$ replaced by $A$ (cuts in $[\mu_t,\mu_{t+1})$, $\mu_{\kappa+1}:=k$); before $p$ and from $k$ on they agree. So $\pi_1\ge v$, and $\pi_1(i)=A$.
For $\pi_2$: every changed row $r\ne k$ receives a value in $(c,B)$, and $\lo(r)\le c$ since $r>p$. A row receiving the value of a later position ($\ell_1\into\mu_1$ or $\ell_1\into k$, $i\into\mu_1$ or $i\into k$, $\mu_t\into\mu_{t+1}$, $\mu_\kappa\into k$) has $\hi(r)$ at least that value; a row receiving the value of an earlier position ($i\into\ell_\lambda$, $\ell_t\into\ell_{t-1}$) receives a smaller value than its own. So the rows $\ne k$ of $\pi_2$ lie in $\Gamma_v$, and $\pi_2(k)=B$.

\emph{Minimality of $\pi_1$} (Lemma~\ref{lem:cert}, $r=i$, $C=\{p\}\cup L\cup\{i\}\cup M\cup\{k\}$).
The first block $p,\ell_1,\dots,\ell_\lambda$ is forward-up (each receives the value of the next of $p,\ell_1,\dots,\ell_\lambda,i$); its rectangles contain no $q'\notin C$, by (a) and the definition of $L$.
The second block $\mu_1,\dots,\mu_\kappa,k$ is backward-down (each receives the value of the previous of $p,\mu_1,\dots,\mu_\kappa$); its rectangles contain no $q'\notin C$, by (a) and the definition of $M$.
Lemma~\ref{lem:move} blocks all chain/non-chain inversions. Within each block the $\pi_1$-values increase. A first-block position $x$ and a second-block position $y$ form an inversion ($\pi_1(x)\ge u^*>A\ge\pi_1(y)$), blocked because $\pi_1(x)\ge u^*>\hi(y)$ by (d). Pairs of non-chain positions are inversions of $v$.

\emph{Minimality of $\pi_2$} (Lemma~\ref{lem:cert}, $r=k$, $C=L\cup\{i\}\cup M\cup\{k\}$).
The positions $\ell_2,\dots,\ell_\lambda$ and, if $\lambda\ge1$, $i$ are backward-down, with empty rectangles by the definition of $L$; the positions $\mu_1,\dots,\mu_\kappa$ are forward-up, with empty rectangles by the definition of $M$.
Chain/chain inversions: the values on $\ell_1,\dots,\ell_\lambda,i$ increase, as do those on $\mu_1,\dots,\mu_\kappa$; $\ell_1$ carries a value $\le A$ smaller than all $\mu$-values; the remaining inversions pair a value $\ge v(\ell_1)=u^*$ with some $\mu$, and are blocked by (d).
It remains to treat $\ell_1$ (or $i$ if $\lambda=0$), which receives $v(f)$ with $f\in\{\mu_1,k\}$, $f>\ell_1$ and $v(f)\in(c,A]$: a \emph{forward-down} move. Let $q\notin C$.
\begin{itemize}[leftmargin=1.5em]
\item $q\in(p,\ell_1)$: $v(q)>A$ by (a) and $v(q)\notin(A,B)$ as $q\notin L$, so $v(q)>B$. If some $z\ge\ell_1$ had $v(z)>v(q)$, then $z>\ell_1$ and the entries at $p,q,\ell_1,z$ would form a $1324$. So $v(q)>\hi(\ell_1)$: blocked.
\item $q=p$: $\pi_2(p)=c<v(f)$, no inversion.
\item $q<p$ with $v(q)>v(f)$: if unblocked, some $r<q$ has $v(r)<v(f)$ and some $z\ge\ell_1$ has $v(z)>v(q)$. If $v(r)>c$, the entries at $r,p,i,k$ (values $v(r),c,B,A$ with $c<v(r)<A$) form a $2143$; so $v(r)<c$. Then $z\ne f$; if $z>f$ the entries at $r,q,f,z$ form a $1324$, and if $z<f$ the entries at $r,q,p,z$ form a $1324$ (as $c<v(f)<v(q)<v(z)$).
\item $q\in(\ell_1,i)$: $v(q)>A\ge v(f)$, no inversion.
\item $q\in(i,k)$ with $v(q)<v(f)$: $v(q)<c$ as $q\notin M$. A position $r\le\ell_1$ with $v(r)<v(q)$ must satisfy $r<p$ by (a), and then the entries at $r,p,q,k$ form a $1324$. So $v(q)<\lo(\ell_1)$: blocked.
\item $q>k$ with $v(q)<v(f)$: if unblocked, some $r\le\ell_1$ has $v(r)<v(q)$ and some $z>q$ has $v(z)>v(f)$, and the entries at $r,f,q,z$ form a $1324$.
\end{itemize}
The same arguments apply with $i$ in place of $\ell_1$ when $\lambda=0$. Pairs of non-chain positions are inversions of $v$.

\emph{Signs.} $\pi_1$ and $\pi_2$ are $v$ composed with cycles of lengths $\lambda+\kappa+3$ and $\lambda+\kappa+2$, so $\ell(\pi_1)\equiv\ell(v)+\lambda+\kappa$ and $\ell(\pi_2)\equiv\ell(v)+\lambda+\kappa+1$; Lemma~\ref{lem:cert} gives the $\varepsilon$'s and $s=(-1)^{\ell(\pi_1)+\ell(\pi_2)}=-1$.
\end{proof}

\begin{remark}
The pair $(a,v^{-1}(1))$ ($1$-indexed) in the configuration of \cite[Thm.~4.18]{CSB21} is an instance of Theorem~\ref{thm:onein} (or of its transpose); the identification of its four minors with explicit smooth intervals is carried out in the proof of that theorem, and the resulting sign is \cite[Prop.~3.9]{CSB23}.
\end{remark}

\section{Inversions with both swap cells outside the band}\label{sec:bothout}

Here no explicit uniform minimum is available (the occupancy of the nine regions cut out by the positions $i,k$ and the values $v(k),v(i)$ does not determine $s$, already for $n=6$; see \S\ref{sec:beyond}). Instead we reduce by peels to four terminal pairs. Two of them need the $\mathrm{SL}$ pair, which in turn needs a rule comparing two cells in the same column.

\subsection{A row-shift rule}

\begin{theorem}\label{thm:jump}
Let $u\in S_n$ be smooth, $d=u^{-1}(0)$, $r\in(d,n-1]$ and $c\in[0,n-1]$. Then $\rook(\Gamma_u(d\mid c))=\emptyset$ iff $\rook(\Gamma_u(r\mid c))=\emptyset$, and if both are nonempty,
\[
\varepsilon(u;d,c)\,\varepsilon(u;r,c)=(-1)^{J+\delta},\qquad J=\#\{x\in[d,r):u(x)>\hi(r)\},\quad \delta=[J\ge1]\cdot[c>\hi(r)].
\]
\end{theorem}
Note that $\hi(d)\ne\hi(r)$ iff $J\ge1$, and that rows $\ge d$ have $\lo=0$.

\begin{proof}
Write $E(u,r,c)=\varepsilon(u;d,c)\varepsilon(u;r,c)$, and $p=u(0)$, $e=u^{-1}(n-1)$, $q=u(n-1)$. We induct on $n$ and try the following steps in order. In every peel used below the block is nonempty, so emptiness transfers by Lemma~\ref{lem:peel}; we do not repeat this.

\emph{Step 1: $\Cz$ available.} The rows $[d,n-1]$ are identical, so $\Gamma_u(d\mid c)=\Gamma_u(r\mid c)$ and $E\in\{0,1\}$. As $u$ is increasing on $[d,n-1]$, $J=0=\delta$.

\emph{Step 2: $\Rz$ available and $d\ge1$.} Both cells have row $\ge1$, hence are good for $\Rz$. Every column $j\ge p$ meets exactly the rows $[0,e]$ of $\Gamma_u$ (the values $\ge p$ sit at increasing positions ending at $e$, and $\lo(x)\le p$ for all $x$), so in $\Gamma_u(x\mid c)$, $x\in\{d,r\}$, row $0$ meets the identical columns $[p,n-1]\setminus\{c\}$. If $p=c=n-1$ this set is empty and both rook sets are empty. Otherwise the row-$0$ peel inserts the first block column, of index $p-[c<p]$, the same for both cells. Deleting row $0$ and the block column $n-1$ (or $n-2$ if $c=n-1$) identifies the fibre as $\Gamma_{u_1}(x-1\mid c_1)$ with $u_1=u^{(0)}$ and $c_1=\min(c,n-2)$ (Lemma~\ref{lem:peelid}). So $E(u,r,c)=E(u_1,r-1,c_1)$, and $u_1^{-1}(0)=d-1$.
If $\hi(r)\ge p$, then $r\le e$ and $\hi(r)=n-1$; so $J=0$ on both sides, and $c>n-1$, $c_1>n-2$ are both false.
If $\hi(r)<p$, then $u_1$ keeps every value $<p$ and lowers every value $>p$ by one, $p$ sits at position $0<d$, so $u(x)>\hi(r)$ iff $u_1(x-1)>\hi(r)$ for $x\in[d,r)$, and $\hi_{u_1}(r-1)=\hi(r)$; also $c>\hi(r)$ iff $c_1>\hi(r)$ (if $c=n-1$ then $c_1=n-2\ge p>\hi(r)$).

\emph{Step 3: $\Cn$ available and $c\ne n-1$.} If $d\ge1$ then $d>e$, since $u$ is increasing on $[0,e]$. If $d=0$ and $r\le e$, rows $0$ and $r$ both have interval $[0,n-1]$, so $E\in\{0,1\}$, and $J=0$ as $\hi(r)=n-1$. Otherwise $r>e$, and in $\Gamma_u(x\mid c)$ the last column meets the identical rows $[0,e]\setminus\{x\}$ (each with interval $[p,n-1]$); this set is nonempty (if $x=d=0\le e$ then $e\ge1$). The last-column peel inserts $n-1$ at the last block position, adding $n-1-e$ inversions if $x\le e$ and $n-2-e$ if $x>e$; the fibre is $\Gamma_{u_2}(x'\mid c)$ with $u_2=u^{(e)}$, $x'=x-[x>e]$. Since $r>e$, this gives $E(u,r,c)=(-1)^{[d\le e<r]}E(u_2,r-1,c)$, with $u_2^{-1}(0)=d-[d>e]$.
Since $r>e$, $\hi(r)\le n-2$ is unchanged in $u_2$, and the value $n-1$ at $e$ is counted in $J$ exactly when $e\in[d,r)$; so $J(u)=J(u_2)+[d\le e<r]$. The factor $\delta$ could change only if $J(u_2)=0<J(u)$ and $c>\hi(r)$. But then $d=0\le e$, and no position in $[0,r)\setminus\{e\}$ holds a value $>\hi(r)$, so the value $n-2$ sits at a position $\ge r$, $\hi(r)=n-2$, and $c>\hi(r)$ would mean $c=n-1$, which is excluded.

\emph{If Steps 1--3 do not apply, then $c=n-1$ and $\Rn$ is available.} Indeed $\Cz$ fails, so $\Rn$ is available (Lemma~\ref{lem:gasharov}). If $d\ge1$, $\Rz$ fails, so $\Cn$ is available and Step 3 failing means $c=n-1$. If $d=0$, $\Rz$ would force $u$ to be the identity (the values $0,\dots,n-1$ at increasing positions), for which $\Cz$ holds; so again $\Cn$ is available and $c=n-1$. Also $q\ge1$, since $q=0$ would give $d=n-1$.

\emph{Step 4: $c=n-1$, $\Rn$ available, $r<n-1$.} Each column $j\le q$ meets exactly the rows $[d,n-1]$ (by $\Rn$ every value $\le j$ sits at a position $\ge d$; and $\hi\ge q$ everywhere). As $q<n-1$ (else $u$ is the identity), in $\Gamma_u(x\mid n-1)$, $x\in\{d,r\}$, the last row meets the identical columns $[0,q]$. The last-row peel inserts the entry $(n-1,q)$, adding $n-2-q$ inversions for both cells; the fibre is $\Gamma_{u_3}(x\mid n-2)$ with $u_3=u^{(n-1)}$, and $u_3^{-1}(0)=d$. So $E(u,r,n-1)=E(u_3,r,n-2)$.
Let $m=\max u[r..n-2]$. If $m>q$ then $\hi(r)=m$ and $\hi_{u_3}(r)=m-1$. If $m<q$, $\Rn$ forces the values in $(m,q)$ to lie after $\pos(m)\ge r$ and before $n-1$, so $m=q-1$, $\hi(r)=q$ and $\hi_{u_3}(r)=q-1$. In both cases $u(x)>\hi(r)$ iff $u_3(x)>\hi_{u_3}(r)$ for $x\in[d,r)$, so $J$ is preserved; and $n-1>\hi(r)$ iff $n-2>\hi_{u_3}(r)$ (both fail exactly when $m=n-1$, which can happen only if $d=0$). So $\delta$ is preserved.

\emph{Step 5: $r=c=n-1$.} Now $u$ has $\Cn$ and $\Rn$ but not $\Cz$, and not $\Rz$ if $d\ge1$. First, $J\ge1$: otherwise every value in positions $[d,n-1)$ is $<q$, and by $\Rn$ the tail $[d,n-1]$ is increasing, which is $\Cz$. As $c=n-1>q=\hi(n-1)$, $\delta=1$, and $J\ge1$ forces $d<n-2$ (position $d$ holds $0$). We must show $E(u,n-1,n-1)=(-1)^{J+1}$.

The cell $(d,n-1)$ is good for $\Rn$; as in Step 4, $\varepsilon(u;d,n-1)=(-1)^{n-2-q}\varepsilon(u_3;d,n-2)$.

For the cell $(n-1,n-1)$ let $R'=\Gamma_u(n-1\mid n-1)$, whose last row is the original row $n-2$, with interval $[0,t']$, $t'=\min(\max(u(n-2),q),n-2)$.
\begin{itemize}[leftmargin=1.5em]
\item \emph{Case B$'$: $d=0$, or $u(n-2)<q$, or every value $\le u(n-2)$ sits at a position $\ge d$.} A column $j\le t'$ of $R'$ meets the rows $x\le n-2$ with $\lo(x)\le j$ (all of them have $\hi(x)\ge\hi(n-2)\ge t'$), i.e.\ the rows from the first position of a value $\le j$ on. These agree for all $j\le t'$ iff no value in $[1,t']$ sits before $d$: automatic if $d=0$; by $\Rn$ if $u(n-2)<q$ (then $t'=q$); and the hypothesis if $u(n-2)>q$ and $d\ge1$ (then $t'=u(n-2)$, since $e<d\le n-2$ gives $u(n-2)\ne n-1$). The last-row peel of $R'$ adds $n-2-t'$ inversions. Deleting the original row $n-2$ and the block column $q$ leaves $\Gamma_u$ minus rows $\{n-2,n-1\}$ and columns $\{q,n-1\}$, which is $\Gamma_{u_3}(n-2\mid n-2)$ by Lemma~\ref{lem:peelid} for $\Rn$.
\item \emph{Case $\neg$B$'$: $d\ge1$, $u(n-2)>q$, and some value $c'\in(0,u(n-2))$ sits before $d$.} If $u(x)>u(n-2)$ for some $x\in(d,n-2)$, the entries at $\pos(c'),d,x,n-2$ form a $2143$. So $\hi\equiv u(n-2)$ on $[d,n-2]$, and the rows of $R'$ meeting its column $0$, namely $[d,n-2]$, are identical. The column-$0$ peel adds $d$ inversions. Its fibre is $\Gamma_u$ minus rows $\{n-2,n-1\}$ and columns $\{0,n-1\}$; since all columns $j\le q$ of $\Gamma_u$ meet exactly the rows $[d,n-1]$, deleting column $0$ or column $q$ gives the same region, so the fibre is again $\Gamma_{u_3}(n-2\mid n-2)$.
\end{itemize}
Hence $E(u,n-1,n-1)=(-1)^{n-2-q+s_1}E(u_3,n-2,n-2)$ with $s_1=n-2-t'$ (B$'$) or $s_1=d$ ($\neg$B$'$). The pair $(d,\,n-2)$ with column $n-2$ in $u_3\in S_{n-1}$ has the same shape (base row $u_3^{-1}(0)=d<n-2$, last row, last column), so by induction $E(u_3,n-2,n-2)=(-1)^{J(u_3)+\delta(u_3)}$ with coupling, where $J(u_3)=\#\{x\in[d,n-2):u(x)>u(n-2)\}$ and $\delta(u_3)=[J(u_3)\ge1]\cdot[u_3(n-2)<n-2]$. It remains to check $J+1\equiv n-2-q+s_1+J(u_3)+\delta(u_3)$:
\begin{itemize}[leftmargin=1.5em]
\item[($\alpha$)] $u(n-2)<q$. By $\Rn$, $u(n-2)=q-1$, so $t'=q$ and $n-2-q+s_1\equiv0$; $J(u_3)=J\ge1$ and $u_3(n-2)=q-1<n-2$, so $\delta(u_3)=1$.
\item[($\beta_1$)] Case B$'$ with $q<u(n-2)\le n-2$. Then $s_1=n-2-u(n-2)$. The values in $(q,u(n-2))$ all sit in $[d,n-3]$ (by B$'$, or trivially if $d=0$), so $J=J(u_3)+u(n-2)-q$, and the identity reduces to $\delta(u_3)=1$; its second factor holds since $u_3(n-2)=u(n-2)-1$. If $J(u_3)=0$, the positions $\ge d$ carry exactly the values $0,\dots,u(n-2)$, so $d=n-1-u(n-2)$ (and $d\ge1$); the $d$ rows above $d$ need columns in $(u(n-2),n-2]$, of which there are $d-1$, so both rook sets are empty (Hall) and there is nothing to prove.
\item[($\beta_1'$)] $d=0$ and $u(n-2)=n-1$. By $\Cn$, $u=0\,1\cdots(q-1)(q+1)\cdots(n-1)\,q$; $t'=n-2$, $s_1=0$, $J=n-1-q$, $J(u_3)=\delta(u_3)=0$; both sides are $\equiv n-q$.
\item[($\beta_2$)] Case $\neg$B$'$. Then $J(u_3)=0=\delta(u_3)$ (shown above). By $\Rn$ the values $0,\dots,q-1$ fill $q$ of the positions in $[d,n-2)$ and the others hold values in $(q,u(n-2))$; so $J=n-1-d-q$ and $J+1\equiv n-d-q\equiv n-2-q+d$.
\end{itemize}
The induction decreases $n$ and ends at Step 1, the identical-rows case of Step 3, or an empty case. Coupling holds at every step.
\end{proof}

\subsection{The SL pair}

\begin{theorem}\label{thm:SL}
Let $v\in S_n$ be smooth with $p=v(0)\ne0$, and $d=v^{-1}(0)$. Then $\rook(\Gamma_v(0\mid0))=\emptyset$ iff $\rook(\Gamma_v(d\mid p))=\emptyset$, and if they are nonempty, $s(v;0,d)=-1$, i.e.\ $\varepsilon(v;0,0)\varepsilon(v;d,p)=(-1)^{d+p+1}$.
\end{theorem}
\begin{proof}
The swap cells of the inversion $(0,d)$ are $(0,0)$ and $(d,p)$. Induction on $n$; for $n=2$, $v=10$ falls under Case 0. Note that $\mathrm{SL}(v)$ and $\mathrm{SL}(v^{-1})$ are equivalent: the $\mathrm{SL}$ pair of $v^{-1}$ is $(0,p)$, with swap cells $(0,0)$ and $(p,d)$, the transposes.

\emph{Case 0: $p=n-1$ or $d=n-1$.} If $p=n-1$, then $e=0$; column $n-1$ of $\Gamma_v(0\mid0)$ meets no row (only row $0$ reaches it), and row $0$ of $\Gamma_v(d\mid n-1)$ is empty (its interval is $[n-1,n-1]$). If $d=n-1$, row $n-1$ of $\Gamma_v$ is $[0,0]$, so it is empty in $\Gamma_v(0\mid0)$, and column $0$ of $\Gamma_v(n-1\mid p)$ meets no row. Both rook sets are empty.

\emph{Case 1: $\Cn$ or $\Rn$ available.} $\Cn$ is good for the pair since $v(0)=p\ne n-1$, and $\Rn$ since $d\ne n-1$. Lemma~\ref{lem:transfer} transfers $s$ and emptiness to the fibre pair. It is the $\mathrm{SL}$ pair of the fibre $v'$: position $0$ is not deleted ($e\ne0$ as $p\ne n-1$, and $d\ne n-1$), the partner $d'$ of $d$ has $v'(d')=0$, and $v'(0)\ne0$. Induction.

\emph{Otherwise $\Cz$ and $\Rz$ are available} (Lemma~\ref{lem:gasharov}).

\emph{Case 2: $p=1$.} By $\Rz$, $v=1\,2\cdots d\,0\,(d+1)\cdots(n-1)$. Then $\Gamma_v(0\mid0)$ is the full board, with minimum $e$; and $\Gamma_v(d\mid1)$ has rows $[1,n-2]$ ($d$ times) and then $[0,n-2]$, with greedy minimum $1\,2\cdots d\,0\,(d+1)\cdots(n-2)$ of length $d$ (Lemma~\ref{lem:onesided}). So $s=(-1)^{0+d+1+0+0+d}=-1$.

\emph{Case 3: $d=1$.} Then $v^{-1}$ falls under Case 2.

\emph{Case 4: condition A: $\pos(1)>d$, or $\max v[\pos(1)..n-1]=v(n-1)$.}
Here $p\ge2$, so $\pos(1)\ge1$, and $v(n-1)\ge1$. Let $R=\Gamma_v(0\mid0)$; its column $0$ is the original column $1$, which meets the original rows $x\ge1$ with $\lo(x)\le1$, i.e.\ $x\ge\min(d,\pos(1))$ (all rows have $\hi\ge1$). These rows are identical: if $\pos(1)>d$ then $\pos(1)=d+1$ by $\Cz$ and $\hi$ is constant on $[d,n-1]$; otherwise $\hi$ is constant on $[\pos(1),n-1]$ by condition A. The column-$0$ peel of $R$ adds $t_1=\min(d,\pos(1))-1$ inversions, and deleting the original column $1$ and row $d$ gives $\Gamma_v$ minus rows $\{0,d\}$ and columns $\{0,1\}$, which is $\Gamma_{v^{(d)}}(0\mid0)$ by Lemma~\ref{lem:peelid}.
The cell $(d,p)$ is good for $\Cz$ with $t_2=d$ (Lemma~\ref{lem:goodcell}(b)); choosing the block row $n-1$, its fibre is $\Gamma_{v^{(d)}}(n-2\mid p-1)$. In $v^{(d)}$ the value $0$ sits at $d'=\pos(1)-[\pos(1)>d]$, and the rows $d'$ and $n-2$ of $\Gamma_{v^{(d)}}$ are identical (both have $\lo=0$; their $\hi$ agree by $\Cz$ if $\pos(1)>d$, by condition A otherwise). So the pair becomes the $\mathrm{SL}$ pair $(0,d')$ of $v^{(d)}$, whose first value is $p-1\ge1$. Both blocks are nonempty ($d<n-1$). The sign changes by $(-1)^{t_1+t_2+(d+p)+(d'+p-1)}=(-1)^{t_1+d'+1}$, which is $+1$: $t_1=d-1$, $d'=d$ if $\pos(1)>d$, and $t_1=\pos(1)-1$, $d'=\pos(1)$ otherwise. Induction.

\emph{Case 5: condition B: condition A for $v^{-1}$}, i.e.\ $v(1)>p$, or every value $\ge v(1)$ sits at a position $\le e$. Apply Case 4 to $v^{-1}$.

\emph{Case 6: none of the above.} Then $v$ is in the corner class of Lemma~\ref{lem:corner} ($v(0)=p\ne0$; $v(n-1)\ne n-1$ since otherwise condition A holds), $p,d\ge2$, and A and B fail. Put $u=v^{(d)}$, $U=v(n-1)$ (so $1\le U<p$ by Lemma~\ref{lem:corner}(i)), and $d_0=\pos(1)$; $\neg$A gives $d_0<d$ and some position in $(d_0,n-1)$ holds a value $>U$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{The cell $(0,0)$.} $v^{-1}$ is in the corner class and condition B fails for $v^{-1}$ (it is condition A for $v$). Lemma~\ref{lem:corner}(iii) for $v^{-1}$, whose maximum sits at position $v(n-1)=U$, and transposition give $\varepsilon(v;0,0)=(-1)^{n-1-U}\varepsilon(u;0,0)$, using $(v^{-1})^{(0)}=u^{-1}$.
\item \emph{The cell $(d,p)$.} It is good for $\Cz$ with insertion position $d$; with the block row $n-1$, $\varepsilon(v;d,p)=(-1)^d\varepsilon(u;n-2,p-1)$.
\item \emph{Row shift.} Apply Theorem~\ref{thm:jump} to $u$, whose $0$ sits at $d_0$, with $r=n-2$ and $c=p-1$. Here $\hi_u(n-2)=U-1<p-1$, and $J=J_v:=\#\{y\in(d_0,n-1):v(y)>U\}\ge1$, so $\delta=1$: $\varepsilon(u;d_0,p-1)\varepsilon(u;n-2,p-1)=(-1)^{J_v+1}$, with coupling.
\item \emph{Induction.} $u(0)=p-1\ge1$, so the $\mathrm{SL}$ pair $(0,d_0)$ of $u$ gives $\varepsilon(u;0,0)\varepsilon(u;d_0,p-1)=(-1)^{d_0+p}$, with coupling.
\end{enumerate}
Multiplying, $\varepsilon(v;0,0)\varepsilon(v;d,p)=(-1)^{n-1-U+d+d_0+p+J_v+1}$, so $s(v;0,d)=-1$ iff $n-U+d_0+J_v\equiv1$.
Let $K=\#\{x<d_0:v(x)\le U\}$. If $K\ge1$, such an $x$ has $2\le v(x)<U$ (the values $0,1,U$ sit at $d,d_0,n-1$), and with a position $y\in(d_0,n-1)$ holding a value $>U$ the entries at $x,d_0,y,n-1$ form a $2143$. So $K=0$. The $n-1-d_0$ positions after $d_0$ hold the $J_v$ values $>U$ and the $U-K$ values in $[0,U]\setminus\{1\}$ not before $d_0$; so $n-1-d_0=J_v+U$, and $n-U+d_0+J_v\equiv 2n-1-2U\equiv1$.
Coupling follows from the chain of equivalences in (1)--(4).
\end{proof}

\subsection{The corner pair}

\begin{theorem}\label{thm:corner}
Let $v\in S_n$ be smooth with $B:=v(0)>A:=v(n-1)$. Then $\rook(\Gamma_v(0\mid A))=\emptyset$ iff $\rook(\Gamma_v(n-1\mid B))=\emptyset$, and if they are nonempty, $s(v;0,n-1)=+1$.
\end{theorem}
\begin{proof}
If $A=0$, then $d=n-1$ and both cells are empty by Case 0 of Theorem~\ref{thm:SL} (with $p=B$, the swap cells of $(0,n-1)$ are those of the $\mathrm{SL}$ pair). Let $A\ge1$, so $d=v^{-1}(0)<n-1$, and $d>0$ as $v(0)=B>0$.

\emph{Move 1.} Theorem~\ref{thm:jump} for $u=v$, $r=n-1$, $c=B$: since $\hi(n-1)=A<B$, $\varepsilon(v;n-1,B)\varepsilon(v;d,B)=(-1)^{J_1+[J_1\ge1]}$ with $J_1=\#\{x\in[d,n-2]:v(x)>A\}$.

\emph{Move 2.} Let $u=(w_0vw_0)^{-1}$; a cell $(r,c)$ of $\Gamma_v$ corresponds to the cell $(n-1-c,n-1-r)$ of $\Gamma_u$, with the same $\varepsilon$. The value $0$ of $u$ sits at $n-1-A$, and the cells $(0,A)$, $(0,0)$ of $v$ become $(n-1-A,n-1)$ and $(n-1,n-1)$. Here $u(n-1)=n-1-d$ and, for $a\in[1,A]$, $u(n-1-a)=n-1-\pos_v(a)$; so Theorem~\ref{thm:jump} with $r=c=n-1$ gives $\varepsilon(v;0,A)\varepsilon(v;0,0)=(-1)^{J_2+[J_2\ge1]}$ with $J_2=\#\{a\in[1,A]:\pos_v(a)<d\}$ (the second factor of $\delta$ is $[d>0]=1$).

\emph{SL.} Theorem~\ref{thm:SL}: $\varepsilon(v;0,0)\varepsilon(v;d,B)=(-1)^{d+B+1}$, with coupling.

Multiplying, $s=(-1)^{J_1+J_2+[J_1\ge1]+[J_2\ge1]+d+B+1}\cdot(-1)^{0+(n-1)+A+B}$.
The positions $[d,n-2]$ hold the $J_1$ values $>A$ and the $A-J_2$ values of $[0,A-1]$ not placed before $d$; so $J_1=n-1-d-A+J_2$ and $s=(-1)^{1+[J_1\ge1]+[J_2\ge1]}$.
$J_1,J_2\ge1$ together is impossible: a value $y\in[1,A-1]$ before $d$ and a value $>A$ at some $x\in(d,n-1)$ give the $2143$ at $\pos(y),d,x,n-1$.
If $J_1=J_2=0$, the positions $\ge d$ carry exactly $\{0,\dots,A\}$; in $\Gamma_v(0\mid A)$ the $A+1$ rows $\ge d$ have $\hi\le A$ and only $A$ columns $\le A$ remain, and in $\Gamma_v(n-1\mid B)$ the $d=n-1-A$ rows $<d$ need columns in $(A,n-1]\setminus\{B\}$, of which there are $d-1$; both are empty.
So in the nonempty case exactly one of $J_1,J_2$ is positive and $s=+1$. Coupling holds along the chain of equivalences.
\end{proof}

By transposition, the same holds for the pair $(v^{-1}(n-1),v^{-1}(0))$ when $v^{-1}(n-1)<v^{-1}(0)$.

\subsection{Reduction to terminal pairs}

\begin{theorem}\label{thm:bothout}
Let $v$ be smooth and $i<k$ an inversion with both swap cells outside $\Gamma_v$; write $A=v(k)<B=v(i)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item An available peel that is good for the pair maps $(v;i,k)$ to an inversion pair of the fibre with both swap cells outside the band, preserving the emptiness of each swap cell and $s$.
\item If no available peel is good, the pair is of type $T_1$ \textup{(}$i=0$, $A=0$: the $\mathrm{SL}$ pair\textup{)}, $T_4$ \textup{(}$k=n-1$, $B=n-1$: its rotation\textup{)}, $T_3$ \textup{(}$i=0$, $k=n-1$: the corner pair\textup{)} or $T_2$ \textup{(}$A=0$, $B=n-1$: its transpose\textup{)}.
\item Consequently the two swap cells are both empty or both nonempty; if nonempty, $s=-1$ when a maximal reduction ends at type $T_1$ or $T_4$, and $s=+1$ when it ends at $T_2$ or $T_3$; a terminal pair of two types has empty swap cells. Since every step preserves $s$, all maximal reductions of a nonempty pair end in $\{T_1,T_4\}$ or all end in $\{T_2,T_3\}$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) is Lemma~\ref{lem:transfer}.
(ii) A peel is bad for the pair iff, respectively, $A=0$, $i=0$, $B=n-1$, $k=n-1$ (\S\ref{ssec:transfer}). By Lemma~\ref{lem:gasharov}, $\Cz$ or $\Rn$ is available and $\Rz$ or $\Cn$ is available; if none of the available ones is good, then ($A=0$ or $k=n-1$) and ($i=0$ or $B=n-1$).
(iii) At $T_1$ (then $k=d$ and $B=p$) use Theorem~\ref{thm:SL}, at $T_3$ Theorem~\ref{thm:corner}, and at $T_4$, $T_2$ their rotation and transpose. Double types are empty: $T_1\cap T_3$ and $T_1\cap T_4$ contain $v(n-1)=0$, $T_1\cap T_2$ means $p=n-1$ (Case 0 of Theorem~\ref{thm:SL}); $T_4\cap T_3$ and $T_4\cap T_2$ are their rotations; $T_2\cap T_3$ is the corner pair with $A=0$. The reduction decreases $n$, so it terminates.
\end{proof}

\begin{example}\label{ex:31402}
Let $v=31402\in S_5$ (so $\Gamma_v$ has rows $[3,4],[1,4],[1,4],[0,2],[0,2]$). The pairs $(0,3)$ and $(0,4)$ are both inversions with both swap cells out of band. For $(0,3)$ (the $\mathrm{SL}$ pair, terminal type $T_1$; $v$ is the smallest member of the class of Case~6 of Theorem~\ref{thm:SL}) the minima are $y_1=2301$, $y_2=3120$ and $s=-1$. For $(0,4)$ (the corner pair: Theorem~\ref{thm:corner} applies directly, and the reduction ends at type $T_3$ after one $\Cz$ peel, at $(2031;0,3)$) the minima are again $2301$ and $3120$, but $s=+1$. So the minima alone do not determine $s$.
\end{example}

\section{Proof of Theorem A and Corollary B}\label{sec:proof}

\begin{proposition}[Desnanot--Jacobi, derivative form]\label{prop:dj}
Let $M=(m_{xy})$ be a generic $n\times n$ matrix, $D=\det M$, and $\partial_{xy}=\partial/\partial m_{xy}$. For rows $i\ne k$ and columns $j\ne l$,
\[
D\,\partial_{ij}\partial_{kl}D-\partial_{ij}D\,\partial_{kl}D=-\,\partial_{il}D\,\partial_{kj}D,
\]
where $\partial_{xy}D=(-1)^{x+y}\det M(x\mid y)$ is the cofactor.
\end{proposition}
\begin{proof}
For $i<k$, $j<l$ this is the classical identity
\[
\det M\det M(ik\mid jl)=\det M(i\mid j)\det M(k\mid l)-\det M(i\mid l)\det M(k\mid j)
\]
multiplied by $(-1)^{i+j+k+l}$, since $\partial_{ij}\partial_{kl}D=(-1)^{i+j+k+l}\det M(ik\mid jl)$ in that case.
The left side is symmetric under $(i,j)\leftrightarrow(k,l)$, so it remains to treat $i<k$, $j>l$. Then $\partial_{ij}\partial_{kl}D=(-1)^{i+j+k+l-1}\det M(ik\mid jl)=-\partial_{il}\partial_{kj}D$, and the identity for the cells $(i,l),(k,j)$ (which is the first case) gives
$D\,\partial_{ij}\partial_{kl}D-\partial_{ij}D\,\partial_{kl}D=-D\,\partial_{il}\partial_{kj}D-\partial_{ij}D\,\partial_{kl}D=-\partial_{il}D\,\partial_{kj}D$.
\end{proof}

\begin{proof}[Proof of Theorem A]
Let $v$ be smooth and $i<k$.

\emph{(1)} Principality and smoothness of $y_1,y_2$ are Theorem~\ref{thm:principal}. Coupling: for a non-inversion both cells are nonempty (Theorem~\ref{thm:noninv}); for an inversion the cells are never both in the band (Lemma~\ref{lem:notboth}), both are nonempty if exactly one is in the band (Theorem~\ref{thm:onein}), and they are both empty or both nonempty if neither is (Theorem~\ref{thm:bothout}).

\emph{(2)} Let $B=X|_{\Gamma_v}$ and $D=\det B$. By Lemma~\ref{lem:csb31} and $\rook(\Gamma_v)=[v,w_0]$ (Theorem~\ref{thm:principal}),
\[
F=\Imm_v(X)=(-1)^{\ell(v)}\sum_{\sigma\ge v}(-1)^{\ell(\sigma)}x_\sigma=(-1)^{\ell(v)}D.
\]
The cells $(i,v(i))$ and $(k,v(k))$ lie in $\Gamma_v$, so derivatives of $F$ in $a=x_{i,v(i)}$, $b=x_{k,v(k)}$ are $(-1)^{\ell(v)}$ times the derivatives of the generic determinant evaluated at $B$.
\emph{First derivatives:} $\partial F/\partial a=(-1)^{\ell(v)}\sum_{\sigma\ge v,\,\sigma(i)=v(i)}(-1)^{\ell(\sigma)}x_\sigma/a$. By Lemma~\ref{lem:cellsign}, $(-1)^{\ell(\sigma)}=(-1)^{\ell(\sigma^{(i)})+i+v(i)}$, and the $\sigma^{(i)}$ run over $[v^{(i)},w_0]$ (Corollary~\ref{cor:vcells}); applying the same identity to $\sigma=v$ and Lemma~\ref{lem:csb31} to the smooth $v^{(i)}$ gives $\partial F/\partial a=\Imm_{v^{(i)}}(X(i\mid v(i)))$. Likewise for $b$.
\emph{Second derivative:} the same computation with Corollary~\ref{cor:vcells}(ii) and Lemma~\ref{lem:cellsign} applied twice gives $\partial^2F/\partial a\partial b=\Imm_{v^{(ik)}}(X(ik\mid v(i)v(k)))$.
This proves the first equality in (2).
For the second, Proposition~\ref{prop:dj} with $j=v(i)$, $l=v(k)$ gives
\begin{align*}
F\,F_{ab}-F_aF_b&=D\,\partial_{ij}\partial_{kl}D-\partial_{ij}D\,\partial_{kl}D\\
&=-(-1)^{i+v(k)}\det B(i\mid v(k))\cdot(-1)^{k+v(i)}\det B(k\mid v(i)),
\end{align*}
where $B(r\mid c)$ denotes deletion in $B$; this holds also when the swap cells are outside $\Gamma_v$, since it is an identity of polynomials in the entries of $B$ (the entries $x_{i,v(k)}$, $x_{k,v(i)}$ of $B$ may be $0$, but the cofactors are still defined). By Lemma~\ref{lem:cofactor}, $\det B(i\mid v(k))=\varepsilon(v;i,v(k))\Imm_{y_1}(X(i\mid v(k)))$ and $\det B(k\mid v(i))=\varepsilon(v;k,v(i))\Imm_{y_2}(X(k\mid v(i)))$, or $0$ when the cells are empty. Hence
\begin{align*}
F\,F_{ab}-F_aF_b&=-\varepsilon(v;i,v(k))\,\varepsilon(v;k,v(i))\,(-1)^{i+k+v(i)+v(k)}\\
&\qquad\cdot\Imm_{y_1}\bigl(X(i\mid v(k))\bigr)\Imm_{y_2}\bigl(X(k\mid v(i))\bigr)\\
&=-s(v;i,k)\,\Imm_{y_1}\bigl(X(i\mid v(k))\bigr)\,\Imm_{y_2}\bigl(X(k\mid v(i))\bigr).
\end{align*}

\emph{(3)} (a) is Theorem~\ref{thm:noninv}; (b) is Lemma~\ref{lem:notboth} and Theorem~\ref{thm:onein}; (c) is Theorem~\ref{thm:bothout}.
\end{proof}

\begin{proof}[Proof of Corollary B]
$F$ is multi-affine in $(a,b)$: $F=\alpha+\beta a+\gamma b+\delta ab$, so $FF_{ab}-F_aF_b=\alpha\delta-\beta\gamma$ does not depend on $a,b$, and $F(a',b')F(a,b)-F(a',b)F(a,b')=(a'-a)(b'-b)(\alpha\delta-\beta\gamma)$ by expansion.
If $X$ is TP, so are its submatrices, and $\Imm_{y_1}$, $\Imm_{y_2}$ of them are positive (Lemma~\ref{lem:csbpos}, $y_1,y_2$ smooth); so $\Delta_{ik}(X)$ is nonzero with sign $-s$ when the cells are nonempty. If $X$ is TNN, the immanants are $\ge0$. If the cells are empty, the right side of Theorem~A is identically $0$.
\end{proof}

\begin{remark}[on the role of the hypotheses]
Smoothness enters twice: through Lemma~\ref{lem:csb31}, applied to $v$, $v^{(i)}$, $v^{(k)}$, $v^{(ik)}$, $y_1$, $y_2$ (all smooth), and through the principality of the swap-cell deletions. No condition on the pair $(i,k)$ is needed. The regions $\Gamma_v(r\mid j)$ and $\Gamma_{y}$ need not coincide; only their rook sets do.
\end{remark}

\begin{example}
For $v=e$ the band is the full board, every pair is a non-inversion with $m=k-i-1$, and $\sigma_C^{(i)}=\sigma_D^{(k)}=e$; Theorem~A is the Desnanot--Jacobi identity for principal minors, and Corollary~B is Koteljanskii's inequality.
For $v=1302\in S_4$ (rows $[1,3],[1,3],[0,2],[0,2]$) the pair $(1,2)$ is an inversion with $A=0$, $B=3$, both swap cells out of band, of terminal type $T_2$; here $y_1=201$, $y_2=120$ and $s=+1$, so $\Imm_{1302}$ is log-submodular in $(x_{1,3},x_{2,0})$ although $(1,2)$ is an inversion.
\end{example}

\section{Beyond the smooth class, and open problems}\label{sec:beyond}

\subsection{\texorpdfstring{Non-smooth $v$: no single-product identity}{Non-smooth v: no single-product identity}}
For non-smooth $v$, $\Imm_v$ is no longer a signed band determinant, and the form of Theorem~A fails.
In an exact computation with Kazhdan--Lusztig immanants computed from the Kazhdan--Lusztig recursion, for every non-smooth $v\in S_4$ and $S_5$ and every pair $i<k$ we tested whether $\Delta_{ik}$ equals $c\cdot\Imm_{y_1}(X(i\mid v(k)))\Imm_{y_2}(X(k\mid v(i)))$ for some $y_1,y_2\in S_{n-1}$ and $c\in\{0,\pm1\}$, at two random integer matrices. No such representation exists for $12$ of the $12$ pairs tested at $n=4$ and $296$ of the $320$ pairs at $n=5$ [numerical, exact arithmetic]. So smoothness is essential to the shape of the identity, not only to the proof.

\subsection{\texorpdfstring{The corner pairs for all $v$, $n\le 6$}{The corner pairs for all v, n at most 6}}
The sign question itself makes sense for every $v$. For the two corner pairs it has been settled by computer for small $n$.

\begin{theorem}[computer-assisted]\label{thm:smalln}
Let $n\le6$ and $v\in S_n$ arbitrary, $p=v(0)$, and let $r=v^{-1}(0)\ne0$ \textup{(}$\mathrm{SL}$\textup{)} or $r=v^{-1}(n-1)\ne0$ \textup{(}$\mathrm{SL}'$\textup{)}. With $a=x_{0,p}$, $b=x_{r,v(r)}$ and $F=\Imm_v$, $\Delta=FF_{ab}-F_aF_b$ is $\ge0$ \textup{(}$\mathrm{SL}$\textup{)} resp.\ $\le0$ \textup{(}$\mathrm{SL}'$\textup{)} on all TNN matrices, and strictly on TP matrices unless $\Delta\equiv0$.
\end{theorem}
For smooth $v$, Theorem~\ref{thm:smalln} is the case $(i,k)=(0,v^{-1}(0))$, resp.\ $(0,v^{-1}(n-1))$, of Corollary~B: by Theorems~\ref{thm:onein} and~\ref{thm:SL} the first pair has $s=-1$ or empty swap cells, and by Theorem~\ref{thm:noninv} the second has $s=+1$. So only non-smooth $v$ need a certificate: $3$, $52$ and $598$ instances for $n=4,5,6$ (none for $n\le3$).
The certificate: every TP matrix is $D\,L(t)U(t')$ with $D$ positive diagonal and $L(t)$, $U(t')$ products of elementary Jacobi matrices in Lusztig (Whitney) parameters for a reduced word of $w_0$ \cite{Cry76,FZ00}. The identity $\Delta(DX)=\frac{(\det D)^2}{d_0d_r}\Delta(X)$ reduces to $D=I$, and $\pm\Delta(L(t)U(t'))$ is a polynomial in $t,t'$ with nonnegative integer coefficients; the TNN statement follows by density \cite{Whi52}. For every non-smooth instance this was verified by exact expansion (for both $L$ and $U$ the reduced word $(s_{n-1})(s_{n-2}s_{n-1})\cdots$; the largest certificate has $5.7\cdot10^7$ monomials; $\Delta\equiv0$ in $0$, $4$ and $66$ instances), in two independently written implementations that agree on the number of monomials of every certificate (Appendix~\ref{app:data}). We regard Theorem~\ref{thm:smalln} as proved per instance by computer; it is not used elsewhere in the paper.

\begin{conjecture}\label{conj:allv}
For every $v\in S_n$ the $\mathrm{SL}$ and $\mathrm{SL}'$ inequalities of Theorem~\ref{thm:smalln} hold on TNN matrices.
\end{conjecture}
For non-smooth $v$ and a general pair $(i,k)$ we do not know whether $\Delta_{ik}$ has a constant sign on TNN matrices.

\subsection{Open problems}
\begin{enumerate}[leftmargin=1.5em]
\item \emph{A closed rule for case (c).} Theorem~A(3c) determines $s$ by a reduction. Is there a closed formula? The occupancy of the nine regions (positions before $i$, between, after $k$) $\times$ (values below $v(k)$, between, above $v(i)$) does not determine $s$: $4$ of the $37$ occupancy patterns occurring at $n=6$ carry both signs, and $13$ of $56$ at $n=7$. Among nonempty both-out pairs at $n=8$, $15\,968$ have $s=+1$ and $3\,482$ have $s=-1$.
\item \emph{Cluster interpretation.} Chepuri and Sherman-Bennett conjecture that the cluster variables of the big open double Bruhat cell of $SL_m$ are Kazhdan--Lusztig immanants $\Imm_v X(R,C)$ of matrices with repeated rows and columns, with $v$ smooth \cite[Conj.~4.4]{CSB23}. If so, is the identity of Theorem~A an exchange relation, and does the sign $s$ have a cluster meaning?
\item \emph{Geometry of out-of-band deletions.} Is there a geometric reason for the principality of $\rook(\Gamma_v(r\mid j))$ at cells outside $\Gamma_v$, as Remark~\ref{rem:geometry} gives for cells inside it?
\item \emph{Non-smooth $v$.} Conjecture~\ref{conj:allv}, and the question of a sign rule for other pairs.
\end{enumerate}

\section{Provenance and use of AI tools}\label{sec:provenance}

\subsection*{Provenance}
The external mathematical inputs are the band-determinant form of smooth Kazhdan--Lusztig immanants and their positivity on totally positive matrices \cite[Lemma~3.1, Cor.~4.19]{CSB21}, their nonnegativity on totally nonnegative matrices \cite{RS06}, Sj\"ostrand's description of Bruhat upper intervals by rook placements \cite{Sjo07}, and Gasharov's factorisation argument \cite{Gas98}, which our peel lemma adapts; Theorem~\ref{thm:smalln} also uses the factorisation of totally positive matrices \cite{Cry76,FZ00} and the density of totally positive matrices \cite{Whi52}.
All of these are published and refereed and are used as stated.
Nothing in the proofs depends on unpublished work by others; \cite{McN26} is cited only for comparison.

\subsection*{Computer-assisted results}
No proof of Theorem~A, Corollary~B or the results of \S\S\ref{sec:prelim}--\ref{sec:proof} uses a computation.
Theorem~\ref{thm:smalln} is computer-assisted for non-smooth $v$: it rests on the exact certificates described in \S\ref{sec:beyond} and Appendix~\ref{app:data}.
The data of \S\ref{sec:beyond} (the non-smooth negative control and the counts in the open problems) and of Appendix~\ref{app:data} are exact computer checks, offered as independent confirmation and not used in any proof.

\subsection*{Use of AI tools}
This work was carried out with substantial assistance from AI systems (Anthropic's Claude models), which were used to search and read the literature, to develop the proofs, to write the code and produce the computer certificates, to referee the arguments, and to draft this text.
The referee reports on the arguments, including a referee of the complete proof before writing and a referee of the whole paper, were also produced by Claude models, working adversarially on separate copies of the files and re-checking the results with their own exact computations; the fixes they asked for have been applied.
These reports are not a substitute for a human expert's reading, and no human expert has yet read the proofs.
The author directed the project and is responsible for its content.

\appendix
\section{Computer checks}\label{app:data}

None of the proofs depends on a computation. The following exact checks were made as independent confirmation; all arithmetic is in integers.

\subsection{\texorpdfstring{Rook sets, exhaustively for $n\le8$}{Rook sets, exhaustively for n at most 8}}
For every smooth $v\in S_n$, $n\le8$, every cell was classified by brute force over $S_{n-1}$ with an explicit Bruhat test (principal means: a unique element of minimum length, every element above it in the set, and size equal to $|[y,w_0]|$). Every statement of Theorems~\ref{thm:principal}, \ref{thm:noninv}, \ref{thm:onein}, \ref{thm:bothout} and Lemma~\ref{lem:notboth} was checked against this data, including every good peel of every both-out pair.

\begin{center}\small
\setlength{\tabcolsep}{3.5pt}\begin{tabular}{rrrrrrrr}
\toprule
$n$ & smooth $v$ & cells (nonempty) & non-inv. & one-in & both-out & $s{=}{+}1$ / $s{=}{-}1$ & good peels\\
\midrule
4 & 22 & 352 (266) & 63 & 24 & 45 & 2 / 0 & 64\\
5 & 88 & 2\,200 (1\,686) & 393 & 198 & 289 & 30 / 2 & 436\\
6 & 366 & 13\,176 (10\,174) & 2\,283 & 1\,380 & 1\,827 & 290 / 36 & 2\,896\\
7 & 1\,552 & 76\,048 (58\,918) & 12\,631 & 8\,712 & 11\,249 & 2\,286 / 398 & 18\,764\\
8 & 6\,652 & 425\,728 (330\,042) & 67\,459 & 51\,504 & 67\,293 & 15\,968 / 3\,482 & 117\,748\\
\bottomrule
\end{tabular}
\end{center}
There were no failures of any kind: no non-principal cell, no non-smooth minimum, no both-in pair, no failure of the explicit minima or of the signs, no one-empty pair, no good peel that changed $s$, emptiness or out-of-band status, and no terminal pair of type ``none''. Terminal types of nonempty both-out pairs at $n=8$: $T_1$, $T_4$: $1\,741$ each ($s=-1$); $T_2$, $T_3$: $7\,984$ each ($s=+1$).
(The last column counts the pairs (both-out inversion, available good peel) over all smooth $v\in S_n$; every intermediate pair of a reduction is itself such a pair for a smaller $v$.)
Beyond $n=8$, principality of all single deletions and the sign rules were checked for every smooth $v$ with $n\le 9$; principality on sampled cells and the signs of the $\mathrm{SL}$ and $\mathrm{SL}'$ pairs were checked on samples up to $n=13$.

\subsection{The identity with true Kazhdan--Lusztig immanants}
Kazhdan--Lusztig polynomials of $S_n$, $n\le6$, were computed from the recursion (validated by $P_{e,2301}=P_{e,3120}=1+q$ and $P_{e,w}=1$ for all other $w\in S_4$). For every smooth $v$ and every pair $i<k$, both sides of Theorem~A were compared: symbolically for $n\le5$ ($1\,030$ identities, including the $880$ at $n=5$) and at ten exact random or totally positive matrices per pair for $n=6$ ($54\,900$ evaluations); the left side was computed both from the multi-affine decomposition $\alpha\delta-\beta\gamma$ and from the immanant form. No failure occurred, and the strict sign $-s$ held at every TP test matrix (generalised Vandermonde matrices $(x_a^{e_b})$ with increasing $x$ and $e$).

\subsection{Certificates for Theorem~\ref{thm:smalln}}
For each of the $3+52+598$ instances with non-smooth $v$ and $n=4,5,6$, the polynomial $\Delta(L(t)U(t'))$ was expanded exactly (python-flint) and the sign of every coefficient read off. Two implementations were used, written independently (separate Kazhdan--Lusztig recursions, parametrisations and immanant expansions; the second expands $\Delta$ slice by slice in the degree of one parameter to save memory). Both found every instance sign-definite, and the numbers of monomials of $\Delta$ agree instance by instance. The first implementation also covered the smooth instances and further charts at $n=5$. The $n=6$ computation takes about $1.6$ hours on one core.

The scripts for the checks of \S\ref{sec:beyond} and of this appendix, including the second implementation of the certificates (but not the first, nor the checks beyond $n=8$), are available with a README giving commands and expected output at \url{https://github.com/telaviv/kl-carroll-immanants} (tag \texttt{v1}).

\bibliographystyle{amsplain}

\end{document}